\documentclass[11pt,a4paper]{article}
\usepackage[width=154mm,top=27mm,bottom=27mm,headheight=23pt,headsep=6mm,footskip=13mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage{xcolor,fancyhdr,enumitem}
\usepackage{tikz}
\usepackage{microtype}
\usepackage[hyperfootnotes=false]{hyperref}
\definecolor{ink}{HTML}{132E42}
\definecolor{slate}{HTML}{425B69}
\definecolor{teal}{HTML}{00675F}
\definecolor{blue}{HTML}{255887}
\definecolor{rust}{HTML}{9F3F1C}
\definecolor{hair}{HTML}{B9CBCF}
\hypersetup{pdftitle={Reversible realizations of five-state Markov chains from three observation lags},pdfauthor={Rui Hao},pdfsubject={Inverse problems for finite-state Markov chains},colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=blue,bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=1}
\renewcommand{\headrule}{\hbox to\headwidth{\color{hair}\leaders\hrule height .4pt\hfill}}
\fancypagestyle{opening}{\fancyhead{}\renewcommand{\headrule}{}}
\setlist[enumerate]{itemsep=3pt,topsep=4pt,leftmargin=1.9em}
\setlist[itemize]{itemsep=2pt,topsep=3pt,leftmargin=1.35em}
\allowdisplaybreaks[1]
\makeatletter
\renewcommand\section{\@startsection{section}{1}{0pt}{-3ex plus -.8ex minus -.3ex}{1.4ex plus .2ex}{\normalfont\Large\bfseries\color{ink}}}
\renewcommand\subsection{\@startsection{subsection}{2}{0pt}{-2.4ex plus -.4ex minus -.3ex}{.9ex plus .2ex}{\normalfont\large\bfseries\color{ink}}}
\makeatother
\newtheoremstyle{formal}{8pt plus 2pt}{7pt plus 1pt}{\itshape}{}{\bfseries\color{ink}}{.}{.5em}{}
\theoremstyle{formal}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\numberwithin{equation}{section}
\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\RP}{\mathbb{RP}}
\newcommand{\one}{\mathbf1}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\mathrm d}
\newcommand{\T}{^{\mathsf T}}
\newcommand{\eps}{\varepsilon}
\newcommand{\M}[1]{\begin{pmatrix}#1\end{pmatrix}}
\newcommand{\sm}[1]{\left(\begin{smallmatrix}#1\end{smallmatrix}\right)}
\newcommand{\vct}{\mathbf v}
\newcommand{\hh}{\mathcal H}
\newcommand{\nsp}{\mathcal N}
\newcommand{\grpA}{\mathsf A}
\newcommand{\grpB}{\mathsf B}

\newcommand{\cP}{\mathcal P}
\newcommand{\cG}{\mathcal G}
\newcommand{\cZ}{\mathcal Z}

\newcommand{\cA}{\mathcal A}
\newcommand{\cU}{\mathcal U}
\newcommand{\cV}{\mathcal V}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\adj}{\operatorname{adj}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Wr}{\operatorname{Wr}}
\newcommand{\Disc}{\operatorname{Disc}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\ft}[1]{\texttt{#1}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv\thinspace #1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi\thinspace #1}}
\newcommand{\opening}[2]{%
 \thispagestyle{opening}
 \begin{center}
 {\sffamily\footnotesize\bfseries\color{teal}#1\par}
 \vspace{9pt}
 {\fontsize{20.8pt}{24.5pt}\selectfont\bfseries\color{ink}#2\par}
 \vspace{10pt}
 {\large Rui Hao\par}
 \vspace{3pt}
 {\footnotesize\itshape 27 December 2026\par}
 \end{center}
 \begingroup\renewcommand{\thefootnote}{}\footnotetext{\noindent\textbf{Rights notice.} No permission is granted to use this manuscript or supplementary materials for training or fine-tuning AI models without the rights holder’s express written consent.}\endgroup
 \vspace{6pt}}
\begin{document}

\opening{PROBABILITY \enspace / \enspace INVERSE PROBLEMS}
{Reversible realizations of five-state\\Markov chains from three observation lags}

\begingroup\small\noindent\textbf{Abstract.}
Consider a continuous-time Markov chain on five states with uniform stationary law, observed through a partition of sizes $2,2,1$. A reversible realization must reproduce the entire curve of two-time observations on those same states. Symmetry and matrix complete monotonicity of the observed curve do not suffice. Under these spectral assumptions and a rank-two condition on the continuous-time coupling, we characterize all triples of positive lags that decide existence. A quartic determined by the lags gives the criterion, including its equality case. On the admissible region the three matrices determine the entire curve. Outside it we construct two chains with strictly positive off-diagonal rates, identical readings and opposite answers. On an integer grid the earliest possible last lag is $26$, attained exactly by $(7,16,26)$ and $(10,19,26)$. The proof relates a ninefold contact determinant of an exponential curve to the discriminant of the same quartic that controls a perturbation of physical generators. If the rank restriction is removed, any five distinct positive lags suffice and any four can fail.
\par\endgroup

\section{What three lags determine}\label{sec:intro}

An observer of the stationary chain sees the pair of states $\{1,2\}$ as a single label, the pair $\{3,4\}$ as a second label, and state $5$ as a third. For a fixed lag the observer knows the joint distribution of these two labels at the beginning and end of the lag. Even if every scalar autocorrelation of a label function is a positive mixture of decaying exponentials, a reversible explanation of all the data can fail. The obstruction can be as concrete as a negative transition rate in every symmetric realization.

Let $Q$ be a real row generator with
\begin{equation}\label{eq:law}
 q_{ij}\ge0\quad(i\ne j),\qquad Q\one=Q\T\one=0.
\end{equation}
We always use the uniform stationary law. Set
\[
 B=\left[\frac{e_1+e_2}{\sqrt2},\frac{e_3+e_4}{\sqrt2},e_5\right],
 \qquad H=\left[\frac{e_1-e_2}{\sqrt2},\frac{e_3-e_4}{\sqrt2}\right].
\]
The measured matrix and its normalization are
\begin{equation}\label{eq:C}
 C(t)=B\T\exp(tQ)B,\qquad C(0)=I_3.
\end{equation}
Writing $N=\diag(2,2,1)$, the label joint probability matrix is $N^{1/2}C(t)N^{1/2}/5$ and its row-conditional version is $N^{-1/2}C(t)N^{1/2}$. Thus all three forms of a reading carry the same information.
\newpage

A \emph{reversible realization} of $C$ is a symmetric matrix $\widetilde Q$ satisfying \eqref{eq:law} and
\[
 B\T\exp(t\widetilde Q)B=C(t)\qquad\text{for every }t\ge0 .
\]
Symmetry is detailed balance for the prescribed uniform law. We fix $B$, the five states and the physical time variable. We allow zero rates in a competing realization and impose no extra permutation symmetry on it. The unknown generating chain itself may violate detailed balance even when a reversible realization exists.

For the time-sampling results we assume the following properties of the whole curve.
\begin{equation}\label{eq:promise}
 C(t)=C(t)\T,\qquad (-1)^j C^{(j)}(t)\succeq0
 \quad(j=0,1,\ldots,\ t>0).
\end{equation}
The inequalities are in the positive semidefinite order. They hold for a reversible chain by spectral decomposition. Define
\begin{equation}\label{eq:rank}
 S=C''(0)-C'(0)^2.
\end{equation}
We refer to $\rk S=2$ as \emph{full coupling}. This condition concerns the continuous-time generator. It need not hold for the corresponding difference $C(2h)-C(h)^2$ at a positive lag $h$.

\begin{definition}
A set of positive lags is \emph{decisive} on a class of chains if any two chains in the class with identical readings at these lags agree on the existence of a reversible realization of their respective whole curves. Each reading is one exact matrix. The zero-lag value is known.
\end{definition}

For $0<t_1<t_2<t_3$, let $u,v,w$ be specified by
\[
 t_1=u+v,\qquad t_2=u+w,\qquad t_3=v+w .
\]
In particular $u=(t_1+t_2-t_3)/2$ can be negative. Define
\begin{equation}\label{eq:quartic}
\begin{aligned}
 R&=u^2+v^2+w^2,\qquad Z=u^2v^2w^2,\\
 D&=4R^2-25(u^2v^2+v^2w^2+w^2u^2),\\
 P(Y)&=(D+Y^2)(D-7Y^2)+60Z(14Y-3R).
\end{aligned}
\end{equation}

\begin{theorem}[Three prescribed lags]\label{thm:triple}
For five-state chains satisfying \eqref{eq:law}, \eqref{eq:promise} and $\rk S=2$, the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The three lags are decisive.
\item The readings determine $C$ uniquely within this class.
\item The lags satisfy
\begin{equation}\label{eq:region}
 \boxed{\quad Z>0,\qquad \max_{Y\in\RR}P(Y)\le0 .\quad}
\end{equation}
\end{enumerate}
When \eqref{eq:region} fails, there are two such chains with strictly positive off-diagonal rates and the same three readings. One chain is symmetric. The curve of the other has no reversible realization.
\end{theorem}

\begin{corollary}[Integer sampling grid]\label{cor:26}
With lags restricted to positive multiples of a fixed $h>0$, the least possible last lag of a decisive triple is $26h$. The two triples attaining this value are
\[
 (7h,16h,26h)\qquad\text{and}\qquad (10h,19h,26h).
\]
Both satisfy the strict form of \eqref{eq:region}.
\end{corollary}

\begin{theorem}[Numbers of observations]\label{thm:counts}
Assume \eqref{eq:law} and \eqref{eq:promise}. At full coupling three positive lags suffice if chosen suitably, and no two suffice even under deterministic adaptive sampling. If the rank restriction is dropped, any five distinct positive lags determine the curve, and no four prescribed positive lags are decisive. For the prefix $h,2h,\ldots,mh$ at a fixed $h>0$, the smallest sufficient $m$ is five, even at full coupling.
\end{theorem}

At full coupling a rule based on $C(h),C(2h)$ selects a sufficient third lag from $3h,5h$ (Section~\ref{sec:counts}). Neither fixed choice works universally. Appendix~\ref{sec:other} treats derivatives and Laplace transforms.

\subsection{Related work}

Kienker \cite{Kienker} studied equivalence under similarities respecting the observed classes in aggregated ion-channel models. Bruno and Pearson \cite{BP} described detailed-balance-preserving transformations for aggregated Markov models. Here the data consist of two-time matrices alone. A similarity acting on the two within-group differences can mix these differences without changing any $C(t)$. Matching the law of an entire label sequence would impose further restrictions. Franco, Kepka and Vel\'azquez \cite{FKV} studied reciprocal injection measurements as tests of detailed balance in a specified chemical network. Our quantifier ranges over all generators compatible with the observed curve.

The complete monotonicity of stationary autocorrelations for reversible chains follows from the spectral representation in Aldous and Fill \cite[\S3.5]{AF}. Relaxation systems admit symmetric dissipative realizations under closely related spectral conditions \cite[Theorem 2]{CVS}. The positive realization problem asks for sign constraints in the state coordinates \cite{BF}. For our fixed grouping and dimension, ten inequalities suffice. In Section~\ref{sec:rates} they force nonzero stationary currents on two specified edges for every generator explaining a particular curve. Skinner and Dunkel \cite{SD} obtain entropy bounds by optimizing over coarse-grained transition statistics.

A rank sum for the matrix weights also appears in Gaussian quadrature for matrix measures \cite{DP}. Our sampling functions are four exponentials with arbitrary prescribed exponents. Their pairwise products generate a curve of quadrics. Two geometric ingredients are related to osculating conics \cite[Theorem 5]{GTT} and Gale duality on rational normal curves \cite[Corollary 3.2 and the examples following it]{EP}. We prove the specific forms we use, including endpoint and multiplicity statements.

\subsection{Proof strategy}

Removing the stationary direction gives a matrix measure of total rank at most four. Agreement of two distinct measures at $0,t_1,t_2,t_3$ forces a projective relation on eight points of an exponential curve. Under \eqref{eq:region} this contradicts the real intersection geometry of two quadrics. The main step is to control the pencil of quadrics through eight points uniformly in their positions and multiplicities.

The same quartic enters the converse through a different calculation. A perturbation of two generators leads to nine scalar matching equations. A two-dimensional Schur complement has determinant proportional to $P$ under an affine change of variable. A simple root gives an exact local solution, and a uniform negative rate bound excludes every symmetric competitor for one of the curves. The case $Z=0$ requires three separate constructions. This last step turns a statement about spectral identification into a sharp result about physical transition rates.

The data are exact. Appendix~\ref{sec:cert} specifies the integer sign checks used in the proof. The mathematical supplement describes the calculations and reports their results.

\clearpage
\section{Symmetric representations and physical rates}\label{sec:rates}

Write $w_0=(\sqrt2,\sqrt2,1)\T$. Both $C(t)$ and its transpose fix $w_0$. Use the following orthonormal basis of the visible plane $w_0^\perp$,
\begin{equation}\label{eq:basis}
 \phi=\frac{(1,1,-2\sqrt2)\T}{\sqrt{10}},\qquad
 \psi=\frac{(1,-1,0)\T}{\sqrt2},\qquad V=[\phi,\psi].
\end{equation}
Define $K(t)=V\T C(t)V$. The two by two matrix $K$ determines $C$ since
\[
 C(t)=w_0w_0\T/5+VK(t)V\T.
\]

\begin{lemma}[Spectral rank]\label{lem:spec}
Under \eqref{eq:law} and \eqref{eq:promise} there is a unique finite matrix measure with distinct support points $\xi\le0$ such that
\begin{equation}\label{eq:spec}
 K(t)=\sum_\xi \ee^{\xi t}W_\xi,\qquad
 W_\xi\succeq0,\qquad \sum_\xi W_\xi=I_2,\qquad
 \sum_\xi \rk W_\xi\le4.
\end{equation}
If $\rk S=2$, the last bound is attained and every nonzero scalar compression of this measure has at least two support points.
\end{lemma}

\begin{proof}
For $a\in\RR^2$, Bernstein's theorem \cite[Theorem 1.4]{SSV} represents $a\T K(t)a$ as the Laplace transform of a positive measure, finite by continuity at zero. Use the variable $\xi$ equal to the negative of the usual Laplace variable. Let $\chi$ be the characteristic polynomial of the restriction of $Q$ to $\one^\perp$. Applying $\chi(\partial_t)^2$ and using Cayley--Hamilton gives
\[
 0=\int_{(-\infty,0]} \chi(\xi)^2\ee^{\xi t}\,\dd\mu_a(\xi),\qquad t>0.
\]
Differentiation is justified by exponential decay. Thus every measure is supported on the real nonpositive roots of $\chi$. Polarization and linear independence of the distinct exponentials give unique positive semidefinite weights, with the stated sum.

If there are $b$ support points, the block Hankel matrix $[K^{(i+j)}(0)]_{0\le i,j<b}$ factors through $\one^\perp$, so has rank at most four. Its Vandermonde factorization has central block $\diag(W_\xi)$ and invertible outer factors. This proves the rank bound. The two-block Hankel matrix with $0\le i,j\le1$ has Schur complement $V\T S V\succeq0$ and rank $2+\rk S$. At full coupling this is four. For a unit vector $a$ the scalar variance is at least $a\T V\T S Va$, since $(a\T K'(0)a)^2\le a\T K'(0)^2a$. It is then strictly positive.
\end{proof}

\subsection{Completions at every rank}

Factor $W_\xi=R_\xi\T R_\xi$ with $R_\xi$ of full row rank. Stacking these factors gives an isometry from $\RR^2$ into a space of dimension $d=\sum_\xi\rk W_\xi$. On this space take the symmetric operator $\bigoplus_\xi \xi I_{\rk W_\xi}$. The isometry identifies the visible plane. The images of that plane under powers of the operator span the space, as polynomial interpolation isolates each spectral projection. Add any nonpositive symmetric operator on a space of dimension $4-d$, identify the resulting space orthogonally with $\one^\perp$ so that the visible vectors are the columns of $BV$, and restore the zero operator on $\Span(\one)$.

This gives all nonpositive symmetric linear representations. Indeed, if $G$ is such a representation on $\one^\perp$ and $J$ embeds the visible plane, then
\[
 \langle G^i Ja,G^j Jb\rangle=a\T K^{(i+j)}(0)b.
\]
Matching like power vectors in two representations therefore gives a well-defined isometry on their spans. This isometry intertwines the operators. The orthogonal complement is invariant and invisible. Thus the choice of the extra block and the orthogonal choice of hidden coordinates exhaust the freedom. A representation is a Markov generator exactly when all its off-diagonal entries in the original state basis are nonnegative.

\subsection{The ten inequalities}

Put $M_j=C^{(j)}(0)$ and write
\begin{equation}\label{eq:blocks}
 [B,H]\T Q[B,H]=\M{A&X\\Y\T&\Lambda},\quad
 E=\M{1&0\\0&1\\-\sqrt2&-\sqrt2},\qquad X=E\bar X,\quad Y=E\bar Y .
\end{equation}
The factorizations follow from $w_0\T X=w_0\T Y=0$. A bar denotes the first two rows for a three by two block and the leading two by two submatrix for a three by three block. Define $L_j=X\Lambda^jY\T$. Taking the first return to the visible block in a matrix product gives
\begin{equation}\label{eq:mom}
 A=M_1,\qquad
 L_j=M_{j+2}-A M_{j+1}-\sum_{i=0}^{j-1}L_iM_{j-i}.
\end{equation}
In particular $L_0=S$ and $L_1=T=M_3-A^3-AS-SA$.

\begin{proposition}[Full coupling]\label{prop:orbit}
Assume \eqref{eq:law}, $A=A\T$, $S\succeq0$, $T=T\T$, and $\rk S=2$. Choose any $F\in\RR^{3\times2}$ with $FF\T=S$ and put
\[
 F^\dagger=(F\T F)^{-1}F\T,\qquad
 \Lambda_* = F^\dagger T(F^\dagger)\T .
\]
The symmetric linear representations with the prescribed stationary direction are precisely
\begin{equation}\label{eq:orbit}
 Q_O=[B,H]\M{A&FO\\O\T F\T&O\T\Lambda_*O}[B,H]\T,\qquad O\in O(2).
\end{equation}
A reversible realization exists if and only if at least one of these matrices passes all ten inequalities below.
\end{proposition}

\begin{proof}
Since $S=XY\T$ has rank two, $X,Y$ have full column rank and $\im X=\im F$. Hence $XL=F$ for some $L\in\GL_2(\RR)$. Cancelling $X$ gives $Y\T=LF\T$, and $T=X\Lambda Y\T$ yields $\Lambda_*=L^{-1}\Lambda L$. The assumed symmetry of $T$ makes $\Lambda_*$ symmetric. The block similarity by $\diag(I_3,L)$ preserves $C$, and the generator spectrum ensures nonpositivity of the symmetric operator. Every symmetric candidate has coupling with Gram matrix $S$, hence of the form $FO$. Its hidden block is then forced by $T$. This proves \eqref{eq:orbit}.

Write $A$ in its general symmetric form annihilating $w_0$,
\begin{equation}\label{eq:macro}
 A(a,b,c)=\M{-a-b&a&\sqrt2\,b\\a&-a-c&\sqrt2\,c\\
 \sqrt2\,b&\sqrt2\,c&-2(b+c)} .
\end{equation}
Let $U,W$ be the first two rows of $FO$, put $\Lambda_O=O\T\Lambda_*O$ and $\chi_O=(\Lambda_O)_{12}$. Within each pair give the first state sign $+$ and the second sign $-$. Multiplication in the state basis gives, for $\sigma,\tau\in\{1,-1\}$,
\begin{equation}\label{eq:rates}
\begin{array}{ll}
 2q_{12}=A_{11}-(\Lambda_O)_{11},&
 2q_{34}=A_{22}-(\Lambda_O)_{22},\\
 q_{\grpA_\sigma,5}=b-\sigma(U_1+W_1),&
 q_{\grpB_\tau,5}=c-\tau(U_2+W_2),\\
 \multicolumn{2}{c}{2q_{\grpA_\sigma,\grpB_\tau}
 =a+\sigma W_1+\tau U_2+\sigma\tau\chi_O.}
\end{array}
\end{equation}
The requirement is that each displayed rate be nonnegative. Row sums already vanish.
\end{proof}

A within-pair swap implements a reflection. It suffices to search rotations. With half-angle parameter $z$, clear the positive denominators in
\[
 O(z)=\frac1{1+z^2}\M{1-z^2&-2z\\2z&1-z^2}.
\]
The six within-pair and between-pair inequalities have degree at most four, and the four singleton inequalities degree at most two. Test every real root of every nonzero polynomial and a point of each complementary interval. Also test the omitted rotation $-I_2$ (equivalent to $I_2$). This procedure retains isolated feasible angles. Formula \eqref{eq:rates} applies unchanged to any symmetric completion at lower rank.

\subsection{A strictly positive family with a sharp threshold}\label{sub:family}

For $\ell>2$, consider the generator
\begin{equation}\label{eq:Qell}
 Q_\ell=
 \M{-4\ell-5&3&5&5&4\ell-8\\
 4\ell-5&-8\ell-13&1&1&4\ell+16\\
 5&5&-4\ell-5&3&4\ell-8\\
 1&1&4\ell-5&-8\ell-13&4\ell+16\\
 4&8\ell+4&4&8\ell+4&-16\ell-16}.
\end{equation}
All row and column sums vanish, all off-diagonal rates are positive and $q_{12}\ne q_{21}$. In \eqref{eq:blocks} its parameters are
\[
 a=6,\quad b=c=4\ell+4,\quad m=8\ell+8,\quad
 \Lambda=-mI_2,\quad \bar X=4\ell I_2,\quad \bar Y=\M{8&4\\4&8}.
\]
Consequently
\[
 \bar S=\M{s&\rho\\\rho&s},\qquad s=32\ell,\quad \rho=16\ell,\qquad T=-mS.
\]
The similarity in Proposition~\ref{prop:orbit} applies directly because $A,T$ are symmetric and $S=E\bar S E\T$ is positive semidefinite of rank two. Thus the observed curve satisfies \eqref{eq:promise} throughout this family.

\begin{proposition}\label{prop:ell}
The curve of $Q_\ell$ has a reversible realization precisely for $2<\ell\le9/2$. At $\ell=8$ every symmetric candidate has an off-diagonal entry at most $-1$.
\end{proposition}

\begin{proof}
The hidden block is forced to be $-mI_2$. The rows $U,W$ in \eqref{eq:rates} have length $\sqrt s$ and inner product $\rho$. The four cross-pair rates require
\[
 6\ \ge\ |W_1|+|U_2|\ \ge\ \rho/\sqrt s=2\sqrt{2\ell}.
\]
The last inequality uses $|U_1|,|W_2|\le\sqrt s$. Equality is attainable with
$U=(\sqrt s,0)$ and $W=(\sqrt s/2,\sqrt{3s}/2)$. The within-pair rates are $2\ell-1$, and the singleton rates are positive since
\[
 (4\ell+4)^2-72\ell=8(2\ell-1)(\ell-2)>0.
\]
This proves the threshold. For $\ell=8$ the smallest cross-pair rate is at most $(6-8)/2=-1$. At the threshold equality in the inner-product estimate forces $U_2=0$ or $W_1=0$, so the feasible orientations are isolated.
\end{proof}

For example, $Q_3$ itself is irreversible but its curve has a reversible realization. The same spectral tests also hold for $Q_8$, where the answer is negative. The following bound describes what the data force on \emph{all} compatible generators, including nonsymmetric ones.

\begin{proposition}[Forced currents]\label{prop:current}
Let $\ell>9/2$. Every generator satisfying \eqref{eq:law} with the same curve as $Q_\ell$ obeys
\[
 \min\{|q_{12}-q_{21}|,|q_{34}-q_{43}|\}\ \ge\ 8\ell/3-12 .
\]
The two bounds are simultaneously sharp, and their common infimum is unchanged when all rates off the diagonal are required to be positive.
\end{proposition}

\begin{proof}
Since $\bar X,\bar Y$ are invertible, $T=-mS$ forces $\Lambda=-mI_2$ for every compatible generator. Write
\[
 \bar X=\M{L&x\\y&M},\qquad \bar Y=\M{U&h\\k&W}.
\]
The rates in both directions between the pairs and the product $\bar X\bar Y\T=\bar S$ give
\begin{equation}\label{eq:current}
 \begin{gathered}
 |x|+|k|\le a,\qquad |y|+|h|\le a,\qquad a=6,\\
 LU+xh=MW+yk=s,\qquad Lk+xW=Mh+yU=\rho .
 \end{gathered}
\end{equation}
As $s>a^2$, swaps within pairs make $L,U,M,W$ positive. Put $d=\rho/a>\sqrt s$. At least one of $L,W$ is at least $d$, and so is at least one of $M,U$. If $L,U\ge d$, then $xh<0$. Transpose the generator if necessary so that $x<0$. Now $\rho\le L(a-|x|)$, whence
\[
 s=LU+xh\ge d^2(1+|x|/a)-a|x|\ge d^2>s.
\]
The same argument excludes $M,W\ge d$. After transposition we may therefore assume $L,M\ge d$ and $U,W<d$. Equation \eqref{eq:current} forces $h,k>0$.
For $x\ge0$ we have $U\le s/d$. For $x<0$ the preceding bound on $L$ gives
\[
 U\le (s+a|x|)(1-|x|/a)/d\le s/d .
\]
Likewise $W\le s/d$. In the original basis the two absolute rate differences are $|L-U|$ and $|M-W|$. Each is at least $d-s/d=8\ell/3-12$.

For sharpness take $\bar X=dI_2$ and $\bar Y=\bar S/d$, with $A,\Lambda$ unchanged. The products in \eqref{eq:mom} are preserved. The singleton rates are positive because $4\ell+4>\max(d,18)$, and within each pair the rate sum $4\ell-2$ exceeds the absolute difference. The cross-pair rates are nonnegative by \eqref{eq:current}. Replacing $d$ by a slightly larger value in both blocks makes them positive as well.
\end{proof}

For $Q_8$ the stationary currents $J_{ij}=(q_{ij}-q_{ji})/5$ thus satisfy $|J_{12}|,|J_{34}|\ge28/15$. At fixed sum $30$ of the two rates on either edge, $z\log((30+z)/(30-z))$ is increasing for $0\le z<30$. Hence the stationary entropy production in natural units satisfies
\[
 \sum_{i<j}J_{ij}\log(q_{ij}/q_{ji})
 \ \ge\ \frac{56}{15}\log\frac{59}{31}>2.4025.
\]
The numerical inequality follows by retaining the terms through degree eleven in the positive power series for $2\operatorname{arctanh}(14/45)=\log(59/31)$. A one-way edge contributes $+\infty$, and a double zero contributes zero. The simultaneous current minimizer above has one-way edges, so this argument gives no equality claim for total entropy production.

\section{Geometry of the lag region}\label{sec:geometry}

Write $\tau=(0,t_1,t_2,t_3)$ and set
\[
 p=t_1,\quad q=t_2-t_1,\quad r=t_3-t_2,\qquad
 u=(p-r)/2,\quad v=(p+r)/2,\quad w=v+q .
\]
Scaling the lags by $\gamma>0$ replaces $P(Y)$ by $\gamma^8 P(Y/\gamma^2)$. Reversing the gaps exchanges $p,r$ and changes only the sign of $u$. We use these operations to study the region of lag ratios. All competing generators in a comparison are evaluated at the same physical times.

\begin{lemma}[An arithmetic test]\label{lem:disc}
With $\Delta_P=\Disc_Y P$, condition \eqref{eq:region} is equivalent to
\begin{equation}\label{eq:sign}
 Z>0,\qquad \Delta_P\ge0,\qquad
 (D\ge0\ \text{or}\ 315RZ>4D^2).
\end{equation}
If $Z>0$ and $\max P>0$, the rightmost real root of $P$ is positive and simple.
\end{lemma}

\begin{proof}
For $Z>0$, $P(y)>P(-y)$ for $y>0$. The equation for a positive critical point is $7y^3+3Dy-210Z=0$. It has exactly one positive root, at which $P$ changes from increasing to decreasing. Write
\[
 -P(Y)/7=Y^4+bY^2-120ZY+c,\quad
 b=6D/7,\quad c=(180RZ-D^2)/7.
\]
If $b<0$, evaluation at $\sqrt{-b/2}$ shows that nonnegativity requires $c>b^2/4$, or $315RZ>4D^2$. Under this strict inequality the monic polynomial is positive for all $Y\le0$. If $b\ge0$ it is strictly convex. In either case, after imposing the last condition of \eqref{eq:sign}, a negative minimum gives precisely two simple real roots and a negative discriminant. A zero minimum gives a multiple real root. A positive minimum gives a positive discriminant, since two conjugate double roots would force a square of a real quadratic with zero linear coefficient, contradicting $Z>0$.
\end{proof}

\begin{lemma}[Two components]\label{lem:geometry}
Up to a common positive factor, \eqref{eq:region} consists of two reflected components. In the component $p<r$ one has
\begin{equation}\label{eq:gaps}
                   p<q<r<p+q .
\end{equation}
Within that component the strict region $\max P<0$ is path connected, and each equality point can be joined to the strict region by a path whose other points are strict.
\end{lemma}

\begin{proof}
Let $\alpha=(Z/R^3)^{1/4}$ and $\kappa=D/\sqrt{ZR}$. At $Y=R\alpha s$,
\[
 P(Y)/(RZ)=\kappa^2-6\kappa s^2-7s^4+840\alpha s-180 .
\]
It suffices to consider $s\ge0$. At $\alpha=0$ the maximum is $\kappa^2-180$ for $\kappa\ge0$, and $16\kappa^2/7-180$ for $\kappa<0$. For positive $\alpha$ the maximum increases strictly with $\alpha$, since its maximizing $s$ is positive. Setting the value and first derivative equal to zero gives exactly
\begin{equation}\label{eq:alpha}
 \begin{gathered}
 -\sqrt{315}/2<\kappa<\sqrt{180},\qquad 0<\alpha\le A(\kappa),\\
 A(\kappa)=s(7s^2+3\kappa)/210,\qquad
 s^2=\frac{-3\kappa+\sqrt{3780-12\kappa^2}}{21},\quad s>0.
 \end{gathered}
\end{equation}
Indeed the critical point is the increasing-side root of $7s^3+3\kappa s=210\alpha$. The other algebraic solution for $s^2$, if nonnegative, cannot yield positive $\alpha$. The function $A$ tends to zero at both ends.

Normalize $R=1$. For every parameter pair in \eqref{eq:alpha}, the three numbers $u^2,v^2,w^2$ in increasing order are the roots of
\begin{equation}\label{eq:cubic}
 X^3-X^2+\frac{4-\kappa\alpha^2}{25}X-\alpha^4=0.
\end{equation}
To check that these parameters really give lags, substitute $s=7/5$ in the nonpositivity condition and use $(\kappa-3s^2)^2\ge0$. This gives $\alpha<0.21$, whence $\alpha^4<0.002$ and the coefficient of $X$ is between $0.135$ and $0.185$. The signs at $0,0.05,0.4,1$ are respectively $-,+,-,+$. Thus the ordered roots are positive and distinct. Taking $u<0<v<w$ gives the first component and taking $u>0$ gives its reflection. The strict parameter strip is path connected. The two closures can meet only when $\alpha\to0$, in which case $|u|:v:w$ tends to $0:1:2$.

To establish \eqref{eq:gaps}, we exclude arithmetic progressions of length three in $\tau$. For a progression containing zero we can use the four values $0,1,2,T$ in any order, since permuting the positive lags permutes $u,v,w$. Direct substitution gives
\[
 P(5-R)=0,\qquad P'(5-R)=3(T-4)(T-3)^2(T+1)^2(T+2).
\]
At $T=3$ we have $Z=0$, and at $T=4$ the polynomial is
$-7(Y+R-5)^3(Y+R-20)$, still with a simple real root. A progression among the three positive lags reduces to the first case by reflection about $t_3/2$. In all cases \eqref{eq:region} fails. The point
\begin{equation}\label{eq:seed}
               (t_1,t_2,t_3)=(1000,2001,3003)
\end{equation}
satisfies the strict test \eqref{eq:sign} by integer substitution. No path in its component can cross $p=q$, $q=r$ or $r=p+q$, which proves \eqref{eq:gaps}.
\end{proof}

\begin{figure}[tbp]
 \centering
 \begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,text=slate,line join=round]
 \fill[teal!2] (0,0) rectangle (12.4,6.51);
 \draw[hair!60,thin] (0.6200,0) -- (0.6200,6.51); \node[below] at (0.6200,0) {$0.22$};
\draw[hair!60,thin] (2.4800,0) -- (2.4800,6.51); \node[below] at (2.4800,0) {$0.25$};
\draw[hair!60,thin] (4.3400,0) -- (4.3400,6.51); \node[below] at (4.3400,0) {$0.28$};
\draw[hair!60,thin] (6.2000,0) -- (6.2000,6.51); \node[below] at (6.2000,0) {$0.31$};
\draw[hair!60,thin] (8.0600,0) -- (8.0600,6.51); \node[below] at (8.0600,0) {$0.34$};
\draw[hair!60,thin] (9.9200,0) -- (9.9200,6.51); \node[below] at (9.9200,0) {$0.37$};
\draw[hair!60,thin] (11.7800,0) -- (11.7800,6.51); \node[below] at (11.7800,0) {$0.40$};
\draw[hair!60,thin] (0,0.4650) -- (12.4,0.4650); \node[left] at (0,0.4650) {$0.60$};
\draw[hair!60,thin] (0,1.3950) -- (12.4,1.3950); \node[left] at (0,1.3950) {$0.63$};
\draw[hair!60,thin] (0,2.3250) -- (12.4,2.3250); \node[left] at (0,2.3250) {$0.66$};
\draw[hair!60,thin] (0,3.2550) -- (12.4,3.2550); \node[left] at (0,3.2550) {$0.69$};
\draw[hair!60,thin] (0,4.1850) -- (12.4,4.1850); \node[left] at (0,4.1850) {$0.72$};
\draw[hair!60,thin] (0,5.1150) -- (12.4,5.1150); \node[left] at (0,5.1150) {$0.75$};
\draw[hair!60,thin] (0,6.0450) -- (12.4,6.0450); \node[left] at (0,6.0450) {$0.78$};
 \draw[slate,thin] (0,6.51) -- (0,0) -- (12.4,0);
 \draw[slate!80,thin,dashed] (0,6.355) -- (12.4,0.155);
 \node[anchor=west] at (0.2,5.15) {$x+y=1$};
 \node[anchor=west] at (-0.3,6.88) {$y=t_2/t_3$};
 \node[anchor=east] at (12.4,-.65) {$x=t_1/t_3$};
 \filldraw[draw=teal,fill=teal!21,line width=.85pt] 
 (7.6467,2.5317) -- (7.6467,2.5317) -- (7.6467,2.5317) -- (7.6466,2.5316) -- 
 (7.6466,2.5316) -- (7.6464,2.5315) -- (7.6461,2.5312) -- (7.6456,2.5309) -- 
 (7.6449,2.5303) -- (7.6438,2.5295) -- (7.6424,2.5284) -- (7.6404,2.5269) -- 
 (7.6378,2.5249) -- (7.6345,2.5224) -- (7.6304,2.5193) -- (7.6253,2.5155) -- 
 (7.6191,2.5109) -- (7.6117,2.5055) -- (7.6030,2.4991) -- (7.5927,2.4917) -- 
 (7.5808,2.4831) -- (7.5670,2.4734) -- (7.5513,2.4623) -- (7.5334,2.4499) -- 
 (7.5132,2.4361) -- (7.4906,2.4207) -- (7.4654,2.4039) -- (7.4373,2.3854) -- 
 (7.4064,2.3652) -- (7.3723,2.3434) -- (7.3350,2.3199) -- (7.2943,2.2946) -- 
 (7.2500,2.2676) -- (7.2020,2.2388) -- (7.1502,2.2084) -- (7.0944,2.1762) -- 
 (7.0345,2.1423) -- (6.9704,2.1068) -- (6.9020,2.0698) -- (6.8292,2.0312) -- 
 (6.7518,1.9911) -- (6.6699,1.9497) -- (6.5834,1.9069) -- (6.4921,1.8630) -- 
 (6.3961,1.8180) -- (6.2954,1.7720) -- (6.1899,1.7251) -- (6.0796,1.6775) -- 
 (5.9646,1.6292) -- (5.8448,1.5804) -- (5.7205,1.5312) -- (5.5916,1.4818) -- 
 (5.4583,1.4323) -- (5.3207,1.3828) -- (5.1789,1.3334) -- (5.0331,1.2843) -- 
 (4.8836,1.2357) -- (4.7305,1.1876) -- (4.5742,1.1402) -- (4.4148,1.0936) -- 
 (4.2529,1.0480) -- (4.0886,1.0035) -- (3.9223,0.9602) -- (3.7546,0.9181) -- 
 (3.5859,0.8776) -- (3.4166,0.8386) -- (3.2472,0.8012) -- (3.0784,0.7657) -- 
 (2.9106,0.7320) -- (2.7446,0.7003) -- (2.5810,0.6707) -- (2.4205,0.6433) -- 
 (2.2637,0.6182) -- (2.1114,0.5955) -- (1.9644,0.5752) -- (1.8234,0.5575) -- 
 (1.6892,0.5423) -- (1.5625,0.5299) -- (1.4442,0.5202) -- (1.3351,0.5134) -- 
 (1.2357,0.5094) -- (1.1469,0.5083) -- (1.0693,0.5101) -- (1.0035,0.5149) -- 
 (0.9501,0.5227) -- (0.9095,0.5335) -- (0.8822,0.5472) -- (0.8686,0.5639) -- 
 (0.8687,0.5835) -- (0.8828,0.6059) -- (0.9109,0.6312) -- (0.9529,0.6592) -- 
 (1.0087,0.6898) -- (1.0779,0.7229) -- (1.1604,0.7585) -- (1.2556,0.7963) -- 
 (1.3630,0.8363) -- (1.4821,0.8784) -- (1.6121,0.9223) -- (1.7525,0.9679) -- 
 (1.9025,1.0151) -- (2.0613,1.0637) -- (2.2281,1.1136) -- (2.4021,1.1645) -- 
 (2.5826,1.2163) -- (2.7686,1.2689) -- (2.9593,1.3221) -- (3.1540,1.3756) -- 
 (3.3519,1.4295) -- (3.5521,1.4834) -- (3.7538,1.5373) -- (3.9564,1.5910) -- 
 (4.1591,1.6444) -- (4.3611,1.6973) -- (4.5619,1.7495) -- (4.7607,1.8010) -- 
 (4.9568,1.8516) -- (5.1497,1.9011) -- (5.3388,1.9495) -- (5.5235,1.9967) -- 
 (5.7033,2.0424) -- (5.8777,2.0867) -- (6.0461,2.1294) -- (6.2081,2.1703) -- 
 (6.3632,2.2095) -- (6.5111,2.2468) -- (6.6513,2.2821) -- (6.7834,2.3153) -- 
 (6.9072,2.3464) -- (7.0223,2.3753) -- (7.1284,2.4019) -- (7.2251,2.4262) -- 
 (7.3124,2.4480) -- (7.3900,2.4674) -- (7.4575,2.4844) -- (7.5150,2.4987) -- 
 (7.5623,2.5106) -- (7.5991,2.5198) -- (7.6255,2.5264) -- (7.6414,2.5303) -- 
 (7.6467,2.5317) -- cycle;
 \filldraw[draw=blue,fill=blue!19,line width=.85pt] 
 (7.6467,2.5317) -- (7.6467,2.5317) -- (7.6467,2.5317) -- (7.6467,2.5317) -- 
 (7.6468,2.5317) -- (7.6471,2.5318) -- (7.6475,2.5319) -- (7.6483,2.5322) -- 
 (7.6494,2.5325) -- (7.6510,2.5331) -- (7.6533,2.5338) -- (7.6563,2.5348) -- 
 (7.6602,2.5361) -- (7.6652,2.5377) -- (7.6714,2.5398) -- (7.6790,2.5423) -- 
 (7.6881,2.5454) -- (7.6990,2.5491) -- (7.7118,2.5535) -- (7.7267,2.5587) -- 
 (7.7438,2.5646) -- (7.7633,2.5715) -- (7.7854,2.5794) -- (7.8102,2.5883) -- 
 (7.8378,2.5984) -- (7.8685,2.6097) -- (7.9023,2.6223) -- (7.9392,2.6363) -- 
 (7.9795,2.6518) -- (8.0232,2.6688) -- (8.0703,2.6875) -- (8.1208,2.7079) -- 
 (8.1748,2.7300) -- (8.2323,2.7540) -- (8.2933,2.7799) -- (8.3576,2.8078) -- 
 (8.4253,2.8378) -- (8.4963,2.8698) -- (8.5705,2.9040) -- (8.6477,2.9404) -- 
 (8.7278,2.9791) -- (8.8107,3.0200) -- (8.8961,3.0633) -- (8.9839,3.1089) -- 
 (9.0740,3.1569) -- (9.1660,3.2073) -- (9.2598,3.2601) -- (9.3551,3.3152) -- 
 (9.4516,3.3727) -- (9.5492,3.4326) -- (9.6476,3.4947) -- (9.7464,3.5592) -- 
 (9.8455,3.6259) -- (9.9445,3.6947) -- (10.0432,3.7656) -- (10.1413,3.8384) -- 
 (10.2386,3.9132) -- (10.3348,3.9897) -- (10.4296,4.0679) -- (10.5227,4.1476) -- 
 (10.6139,4.2286) -- (10.7030,4.3107) -- (10.7897,4.3938) -- (10.8737,4.4777) -- 
 (10.9548,4.5621) -- (11.0329,4.6467) -- (11.1075,4.7314) -- (11.1787,4.8158) -- 
 (11.2460,4.8997) -- (11.3093,4.9827) -- (11.3685,5.0645) -- (11.4233,5.1448) -- 
 (11.4735,5.2232) -- (11.5190,5.2993) -- (11.5596,5.3728) -- (11.5951,5.4433) -- 
 (11.6253,5.5104) -- (11.6502,5.5737) -- (11.6695,5.6329) -- (11.6833,5.6875) -- 
 (11.6913,5.7372) -- (11.6935,5.7816) -- (11.6898,5.8204) -- (11.6802,5.8533) -- 
 (11.6646,5.8800) -- (11.6431,5.9002) -- (11.6156,5.9139) -- (11.5822,5.9207) -- 
 (11.5430,5.9207) -- (11.4981,5.9136) -- (11.4476,5.8996) -- (11.3917,5.8786) -- 
 (11.3304,5.8507) -- (11.2642,5.8160) -- (11.1930,5.7748) -- (11.1173,5.7272) -- 
 (11.0373,5.6735) -- (10.9532,5.6140) -- (10.8654,5.5489) -- (10.7741,5.4787) -- 
 (10.6797,5.4038) -- (10.5825,5.3244) -- (10.4828,5.2410) -- (10.3810,5.1539) -- 
 (10.2773,5.0637) -- (10.1722,4.9707) -- (10.0659,4.8753) -- (9.9587,4.7780) -- 
 (9.8510,4.6791) -- (9.7431,4.5790) -- (9.6353,4.4781) -- (9.5279,4.3768) -- 
 (9.4212,4.2755) -- (9.3154,4.1744) -- (9.2110,4.0741) -- (9.1080,3.9747) -- 
 (9.0069,3.8766) -- (8.9077,3.7801) -- (8.8109,3.6856) -- (8.7166,3.5932) -- 
 (8.6251,3.5033) -- (8.5366,3.4162) -- (8.4513,3.3320) -- (8.3693,3.2510) -- 
 (8.2910,3.1734) -- (8.2164,3.0995) -- (8.1458,3.0294) -- (8.0794,2.9633) -- 
 (8.0172,2.9014) -- (7.9594,2.8439) -- (7.9062,2.7908) -- (7.8577,2.7424) -- 
 (7.8139,2.6988) -- (7.7751,2.6600) -- (7.7413,2.6262) -- (7.7125,2.5975) -- 
 (7.6889,2.5739) -- (7.6704,2.5554) -- (7.6572,2.5422) -- (7.6493,2.5343) -- 
 (7.6467,2.5317) -- cycle;
 \draw[teal,line width=.55pt] (3.6723,0.9419) -- (2.9,2.25) -- (1.95,2.25);
 \node[above,teal] at (2.7,2.25) {$(7,16,26)$};
 \draw[blue,line width=.55pt] (10.8262,4.5188) -- (9.5,5.58) -- (8.75,5.58);
 \node[above,blue] at (9.2,5.58) {$(10,19,26)$};
 \draw[rust,line width=.55pt] (7.6467,2.5317) -- (9.2,1.20) -- (10.4,1.20);
 \node[below,rust] at (9.85,1.2) {$(1,2,3)$};
 \filldraw[draw=white,fill=teal] (3.6723,0.9419) circle(2.4pt);
 \filldraw[draw=white,fill=blue] (10.8262,4.5188) circle(2.4pt);
 \filldraw[draw=rust,line width=.85pt,fill=white] (7.6467,2.5317) circle(2.7pt);
 \end{tikzpicture}
 \caption{The two components of \eqref{eq:region} in normalized lag coordinates. The solid boundaries are included except for the common open point. The filled points are the two earliest integer designs. Reflection in the dashed line exchanges the components. The plot uses \eqref{eq:alpha}--\eqref{eq:cubic}.}
 \label{fig:region}
\end{figure}

\begin{example}[An equality point]\label{ex:boundary}
Set $R=1$, $D=0$ and $Z=4/5145$. Recover the lags from \eqref{eq:cubic}. Then
\[
             P(Y)=-7(Y-2/7)^2(Y^2+4Y/7+12/49).
\]
At fixed $R,D$, a small increase in $Z$ preserves the three distinct positive roots of \eqref{eq:cubic} and makes $P(2/7)>0$. The nonsingularity proof below will explain why the double root itself is allowed.
\end{example}

\subsection{The grid and the recovery step}\label{sub:grid}

Assuming Theorem~\ref{thm:triple}, Corollary~\ref{cor:26} follows by a finite sign check. For $aY^4+cY^2+bY+f$ the discriminant obeys
\begin{equation}\label{eq:discformula}
 27\Delta=4(12af+c^2)^3-(72acf-27ab^2-2c^3)^2.
\end{equation}
Loop over $1\le i<j<k\le26$, use $(t_1,t_2,t_3)=(2i,2j,2k)$ to clear halves, and evaluate \eqref{eq:sign}. The table separates cases in the order shown. A progression may use the known lag zero.
\begin{center}
\small
\begin{tabular}{lrrrrr}
\toprule
Last index & Progression & Other $Z=0$ & Other $\max P>0$ & Decisive & Total\\
\midrule
At most $25$ &400&136&1764&0&2300\\
Exactly $26$ &48&12&238&2&300\\
\bottomrule
\end{tabular}
\end{center}
The two surviving triples both give $(R,D,Z)=(1523,86841,3186225)$ in the doubled units, and
\[
 P(Y)=-7Y^4-521046Y^2+2676429000Y-865930362219 .
\]
Since $P''\le-1042092$, the tangent quadratic at $435$ gives
\[
 \max P\le P(435)+\frac{P'(435)^2}{4\cdot521046}
          =-\frac{460482359414256}{9649}<0 .
\]
The supplement reports a separate count by Sturm sequences.

For the first triple, the actual spectral recovery problem reduces to
\begin{equation}\label{eq:recovery}
 \sum_{i=1}^4 z_i^j b_i b_i\T=K(jh),\qquad
 j\in\{0,7,16,26\},\quad 0<z_i\le1,\quad b_i\in\RR^2 .
\end{equation}
Here one splits each weight into rank-one terms. Aggregate all weights with equal $z_i$, then take $\xi_i=h^{-1}\log z_i$. Theorem~\ref{thm:triple} and its proof guarantee a unique aggregated measure. The second triple changes only the powers. Proposition~\ref{prop:orbit} completes the decision. For arbitrary real lags the exponents in \eqref{eq:recovery} need not be integers. Decisiveness is an exact identifiability statement, with no claim of an algorithm in a particular bit model for arbitrary real inputs.

\section{From two spectral measures to a pencil of quadrics}\label{sec:pencil}

For $\tau=(0,t_1,t_2,t_3)$ put $\vct(x)=(\ee^{\tau_i x})_{i=0}^3$. For a symmetric $4$ by $4$ matrix $G$ define
\[
                      f_G(x)=\tfrac12\vct(x)\T G\vct(x).
\]
A node of multiplicity $h$ prescribes the vanishing of derivatives of orders $0,\ldots,h-1$. We shall use the elementary fact that a nonzero sum of $b$ exponentials with distinct real exponents has at most $b-1$ real zeros with multiplicity. Divide by the exponential with smallest exponent, differentiate and apply Rolle's theorem inductively. In particular any four distinct vectors $\vct(x)$ are independent. The same argument gives independence of four conditions with multiplicities.

\begin{theorem}[Eight-point pencil]\label{thm:8}
Assume \eqref{eq:region}. For eight real nodes counted with multiplicity, the symmetric matrices $G$ for which $f_G$ vanishes at these nodes form a two-dimensional vector space. Every nonzero member has positive determinant if at least two nodes are distinct. This also holds when all nodes coincide and $\max P<0$.
\end{theorem}

The ten exponents in $f_G$ are distinct by Lemma~\ref{lem:geometry} and reflection, so the dimension follows from the zero bound. We prove the determinant assertion in Sections~\ref{sec:compact}--\ref{sec:eight}. First we deduce the uniqueness implication of Theorem~\ref{thm:triple}.

\subsection{A bilinear relation from equal readings}

Suppose two measures of the form \eqref{eq:spec} have equal readings at the four entries of $\tau$ but differ. We need full coupling only for one measure. At each node diagonalize the difference of the two weights, retaining nonzero eigenvalues and absorbing their absolute square roots into the vectors. The result is
\begin{equation}\label{eq:diff}
 \sum_{i=1}^m \sigma_i\,\vct(x_i)\otimes u_i u_i\T=0,\qquad
 \sigma_i\in\{-1,1\},\quad u_i\in\RR^2\setminus\{0\},\quad m\le8 .
\end{equation}
The bound follows by subadditivity of rank. Vectors at a repeated node are independent. There are at least five distinct nodes by independence of four exponential columns.

The $u_i$ span $\RR^2$. Otherwise all differences are multiples of a single rank-one form $uu\T$, with at least three coefficients of the same sign. At each of these three nodes the corresponding larger positive semidefinite weight has $u$ in its range. Indeed its kernel lies in $u^\perp$. Compression to $u^\perp$ loses at least one rank at each such node. The common compressed measure would have total rank at most one, contrary to Lemma~\ref{lem:spec} for the fully coupled measure.

If $m<8$, pad the sum to eight terms using new distinct nodes, nonzero vectors and $\sigma_i=0$ for the added terms. The square matrix with columns $\vct(x_i)\otimes u_i$ has two independent right null vectors, with entries $\sigma_i(u_i)_j$ for $j=1,2$. Choose two independent left null vectors and regard them as rows of a $2$ by $2$ matrix $L(v)$ linear in $v\in\RR^4$. Then
\[
                         L(\vct(x_i))u_i=0 .
\]
The determinant of $L$ is a nonzero quadratic polynomial. To see this, if the determinant vanished identically, unique factorization and independence of the rows would force both rows to have the form $\ell_j(v)a\T$ for a fixed nonzero $a$. In fact a row with coprime linear entries would make the second row a constant multiple of it. Multiplying \eqref{eq:diff} by $a$ in the last factor gives a nontrivial vector relation on the nodes since the original $u_i$ span $\RR^2$. Independence of the directions at any repeated node precludes cancellation there when some $a\T u_i\ne0$. Thus at least five distinct nodes have a nonzero image, and both linear forms $\ell_j$ vanish at all of them, which is impossible.

If a node is repeated, then $L$ vanishes as a matrix at its vector. Its determinant has zero gradient there and vanishes at least twice along the curve. This would give a singular member of the eight-point pencil, contrary to Theorem~\ref{thm:8}. Thus the eight nodes are distinct. Also $v\mapsto L(v)$ is a linear isomorphism onto the matrix space, since a nonzero kernel vector would again give a singular quadratic form.

\subsection{The two real components}

\begin{lemma}\label{lem:circles}
For eight distinct nodes under \eqref{eq:region}, let $G_0,G_1$ be a real basis of the pencil. The common zero set on the unit sphere $S^3$ is the union of two disjoint circles, each invariant under the antipodal map. The normalized eight vectors lie on the same circle.
\end{lemma}

\begin{proof}
For any such pencil with all nonzero real members nonsingular, $G_0v,G_1v$ at a common unit zero $v$ are independent and orthogonal to $v$. For a smooth path of bases solve
\begin{equation}\label{eq:transport}
 v'\in\Span(G_0v,G_1v),\qquad
       2(G_iv)\T v'=-v\T G_i'v,\qquad i=0,1 .
\end{equation}
The Gram matrix is invertible, and this odd vector field is tangent to the total zero set over the path. Compactness and uniqueness for the ordinary differential equation give antipodal-equivariant identifications of the fibers in either direction. Local choices of basis suffice by concatenation.

To identify a fiber, put $J_0=G_0^{-1}G_1$. This operator is self-adjoint for the symmetric bilinear form $g(v,w)=v\T G_0w$ and has no real eigenvalues. On its complex generalized eigenspaces define $J$ to be $\mathrm i I$ in the upper half-plane and $-\mathrm i I$ in the lower. Hermite interpolation, with the required positive-order derivatives zero on the Jordan blocks, realizes $J$ as a real polynomial in $J_0$. Replace $G_1$ by $G_0((1-s)J_0+sJ)$ for $0\le s\le1$. These matrices are symmetric, and each eigenvalue of the operator in parentheses stays in its original half-plane. Nonsingularity is preserved throughout.

At the endpoint, $J^2=-I$ and hence $J$ defines a complex structure. The complex symmetric form $g(v,w)-\mathrm i g(v,Jw)$ is nondegenerate and is congruent over $\CC$ to the polarization of $z_1^2+z_2^2$. The two complex null lines cut the original unit sphere in disjoint antipodally invariant circles. Transport by \eqref{eq:transport} proves the first assertion.

To locate the marked points, first move the lags into the strict region along the path in Lemma~\ref{lem:geometry}, keeping the eight nodes fixed. Then contract the nodes to zero. Divided differences extend the equations smoothly to the derivative conditions at coalescence. Their rank remains eight. Theorem~\ref{thm:8} supplies nonsingularity on both paths, which can be taken piecewise smooth. A continuous section cannot change components under the identifications \eqref{eq:transport}. At the final point all eight sections agree, so they started on the same circle. The order of the two paths avoids the possible singularity at total coalescence on the equality boundary.
\end{proof}

\subsection{A ninth intersection and the common-component case}

On the projective quadric $\det L=0$ write a nonzero rank-one matrix as
\[
 L(v)=a\,(-u_2,u_1),\qquad [a],[u]\in\RP^1.
\]
These are the two ruling coordinates. The second independent quadric restricts to a form $G(a,u)$ of bidegree $(2,2)$ which is nonzero, since the only quadratic equation of all rank-one matrices is the determinant up to scale. Its real zero set consists of the two circles of Lemma~\ref{lem:circles} modulo antipodes.

Choose $a_i$ using the already fixed representatives $u_i$. Apply $L$ to the first factor of \eqref{eq:diff}, then undo the fixed rotation of the row vector. This gives
\[
                    \sum_i\sigma_i a_i\otimes u_i^{\otimes3}=0.
\]
The space $\RR^2\otimes\Sym^3\RR^2$ has dimension eight. Dependence of the eight columns therefore yields a nonzero equation
\[
              J(a,u)=a_1 P_3(u)+a_2 Q_3(u)=0
\]
at all eight points, where the coefficients are binary cubics. Multiplying by $a_1^2+a_2^2$ gives bidegree $(3,3)$. Pairing each factor in $a$ with a factor in $u$ writes this as a homogeneous cubic in the entries of $L(v)$, hence an odd continuous function on $S^3$. It vanishes somewhere on the other antipodally invariant circle. The resulting ninth projective point is distinct from the original eight.

We give the intersection count explicitly to include common real components. Write $j$ for the degree of the greatest common divisor of $P_3,Q_3$ and $P_0,Q_0$ for the remaining coprime forms. Then $J=0$ consists, over the reals, of at most $j$ lines of fixed $[u]$ and the graph
\[
                     [a]=[-Q_0(u):P_0(u)] .
\]
This description also covers one identically zero coefficient. A restriction of $G$ to a line has degree two. On the graph the restriction has degree $8-2j$. Unless some restriction vanishes identically, the total number of distinct common points is at most $2j+8-2j=8$.

Any line or graph lying entirely in $G=0$ is an embedded compact circle in a smooth one-dimensional manifold. It is open and closed there and must be a whole component. The component with the eight marked points cannot be a line, by independence of four exponential columns. If it is the graph, the linear polynomial $a_1P_0+a_2Q_0$ divides $G$ over the rational function field in $u$ and hence by Gauss's lemma in the polynomial ring. Thus $3-j\le2$. The four projective coordinates on the graph have degree at most three in $u$. The ten quadrics then restrict to binary forms of degree at most six, a space of dimension at most seven. At least three independent quadrics would contain the eight points, contradicting the dimension two in Theorem~\ref{thm:8}. Finally, a common component on the unmarked circle contributes no marked point. If it is a line, the remaining restrictions can account for at most $2(j-1)+(8-2j)=6$ marked points. If it is the graph, at most $2j\le6$ marked points remain possible. In either count any further common component also contributes no marked point by the preceding argument. This proves uniqueness, subject only to Theorem~\ref{thm:8}.

\section{Exponential contacts and limits at infinity}\label{sec:compact}

By reflection it suffices to prove Theorem~\ref{thm:8} in \eqref{eq:gaps}. Indeed the reflected vector is obtained by reversing the coordinates of $\vct(-x)$ and multiplying by $\ee^{t_3x}$. This preserves multiplicities and acts by congruence on the quadratic forms. In this section and the next four put
\[
 d=q-p,\qquad e=r-q,\qquad a=p-e .
\]
All three of $a,d,e$ are positive. In increasing order the ten frequencies $m_i$ of $f_G$ and their coefficient matrix are
\begin{equation}\label{eq:layout}
\begin{aligned}
 m={}&(0,p,2p,p+q,2p+q,p+q+r,\\
     &\hspace{18mm} 2p+2q,2p+q+r,2p+2q+r,2p+2q+2r),\\
 f_G(x)&=\sum_{i=0}^9 c_i\ee^{m_i x},\qquad
 G=\M{2c_0&c_1&c_3&c_5\\c_1&2c_2&c_4&c_7\\
 c_3&c_4&2c_6&c_8\\c_5&c_7&c_8&2c_9}.
\end{aligned}
\end{equation}

\subsection{Endpoint conditions}

We say that a configuration has $k$ left and $l$ right conditions if it imposes
\[
       c_0=\cdots=c_{k-1}=0,\qquad c_{10-l}=\cdots=c_9=0.
\]
An empty string imposes no restriction. Finite nodes impose zeros counted with multiplicity. The total number of conditions is the sum of the finite multiplicities and $k+l$. By the exponential zero bound, any such list of at most ten conditions is independent. A list of nine determines one nonzero vector of coefficients up to scale. All its retained coefficients are nonzero and alternate in sign, by the signed maximal-minor formula and Lemma~\ref{lem:exponential} below.

\begin{definition}\label{def:nine}
A \emph{nine-point configuration} in the rest of the proof has exactly nine conditions and
\begin{equation}\label{eq:median}
                         0\le k\le4,\qquad 0\le l\le4 .
\end{equation}
The fifth entry of the ordered list, counting endpoint conditions as entries at infinity, is therefore finite.
\end{definition}

These bounds are essential. With $k=5,l=0$, the first two rows in \eqref{eq:layout} have entries only in the final column and the determinant is identically zero. For $l\ge5$ the final row vanishes.

The first two conditions at each end correspond to the constant and linear terms of the quadratic form evaluated on the formal arcs $e_0+s e_1$ and $e_3+s e_2$ in $\RR^4$, here indexed from zero. For a linear form, any list of at most four initial Taylor conditions, with at most two at each end, is independent. Delete the indicated end coordinates and use the same exponential zero bound on the remaining coordinates.

\begin{lemma}\label{lem:rankthree}
A nonzero singular $G$ satisfying at least eight conditions with $k,l\le2$ has rank three. This remains true if one end has three conditions and the other at most two.
\end{lemma}
\begin{proof}
Over $\CC$, a quadratic form of rank at most two factors into linear forms. Each nonzero linear factor can account for at most three conditions, by taking a nonzero real or imaginary part. Orders of vanishing add at finite points. At an endpoint use the product of the two formal linear expansions, truncating the required order to at most two. Even after discarding a third condition at one end, at least seven conditions remain.
\end{proof}

\subsection{Confluent positivity and compactness}

For an $n$-tuple $x$ set $\Delta(x)=\prod_{i<j}(x_j-x_i)$. For distinct entries of $\lambda,x$ define
\[
        \hh(\lambda,x)=\frac{\det[\ee^{\lambda_i x_j}]_{i,j=1}^n}
                                    {\Delta(\lambda)\Delta(x)} .
\]

\begin{lemma}\label{lem:exponential}
The quotient extends analytically across all coincidences of either tuple, with
\begin{equation}\label{eq:H}
 \hh(\lambda,x)\ge
 \frac{\exp(-\|x\|_\infty\sum_{i=1}^n|\lambda_i|)}
      {\prod_{j=1}^{n-1}j!}>0 .
\end{equation}
If $x_j\le-M$ for all $j$ and $\mu_i\ge\lambda_i$ for all $i$, then
\[
     \frac{\hh(\mu,x)}{\hh(\lambda,x)}
          \le \exp\left(-M\sum_i(\mu_i-\lambda_i)\right).
\]
\end{lemma}
\begin{proof}
The numerator alternates separately in the two tuples. Successive divided differences give the analytic extension, with confluent columns or rows interpreted as derivatives divided by factorials. For $x_1<\cdots<x_n$, put $x^{(n)}=x$ and integrate over the interlacing arrays
\[
       x_i^{(j+1)}\le x_i^{(j)}\le x_{i+1}^{(j+1)}
                      \qquad (1\le i\le j<n).
\]
Let $S_j=\sum_i x_i^{(j)}$, $S_0=0$. Factoring $\ee^{\lambda_n x_i}$ from column $i$ gives a last row of ones. Subtract the preceding column in order from right to left. Each difference becomes an integral of a derivative, producing a factor $\lambda_i-\lambda_n$ in each remaining row. Expansion along the last row cancels the signs. Iterating gives
\begin{equation}\label{eq:interlace}
 \hh(\lambda,x)=\frac1{\Delta(x)}
  \int\exp\left(\sum_{j=1}^n\lambda_j(S_j-S_{j-1})\right)
                             \prod_{j<n}\dd x^{(j)} .
\end{equation}
Each $S_j-S_{j-1}$ belongs to $[x_1,x_n]$, by the two interlacing inequalities. The exponential Taylor series at the fully coincident tuple $\lambda=0$ gives $\hh(0,x)=1/\prod_{j=1}^{n-1}j!$. Comparison under the integral proves both bounds. Continuity proves them even when both tuples have repeats.
\end{proof}

\begin{lemma}[Compactness for nine conditions]\label{lem:compact}
Let the lag vectors vary in a compact subset of \eqref{eq:gaps}. Translate the fifth entry of each nine-point configuration, in the sense of Definition~\ref{def:nine}, to zero and normalize the coefficient vector to Euclidean norm one. Every such sequence admits a subsequence whose limiting coefficients solve another nine-point configuration at the limiting lags. Translation and normalization preserve the sign of the determinant.
\end{lemma}
\begin{proof}
If the fifth entry is $z$, the substitution $x\mapsto x+z$ multiplies the coefficients by $\ee^{m_i z}$ and acts on $G$ by a positive diagonal congruence. Scaling $G$ multiplies its determinant by a fourth power. Fix $k,l$ along a subsequence, delete their columns and take limits in the extended real line of all the finite nodes. The zero at the fifth entry remains finite.

Suppose $b$ nodes escape to the left. Consider their matrix of evaluation rows, using divided differences at coincident nodes. Compare any maximal minor with the minor on the leftmost $b$ available columns. The new ordered frequencies dominate the latter entry by entry. Unless the columns agree, the sum of the increases has a uniform positive lower bound, by compactness and strict separation of frequencies. The Vandermonde ratio for the frequencies is uniformly bounded. The row Vandermonde cancels, also in the confluent limit. By Lemma~\ref{lem:exponential} the ratio of the minors tends to zero. Cramer's rule implies convergence of the row span to the first $b$ available coordinate rows. The right-hand assertion follows by negating the nodes and reversing the negated frequencies. This comparison does not require comparable escape speeds.

The finite clusters give the limiting derivative conditions by divided differences. The extra endpoint rows are disjoint and there are at most four at either end including those originally prescribed. All nine limiting constraints are independent. The normalized coefficient vector has a convergent subsequence with nonzero limit and satisfies these constraints.
\end{proof}

\section{Projection from a point of the exponential curve}\label{sec:projection}

A singular rank-three quadric in projective three-space is a cone. To control a first singular member of a pencil, we first show that its vertex cannot be on the exponential curve, including the two limiting points.

\subsection{Six products on a plane curve}

Project from a finite point $[\vct(x_0)]$. Translate to $x_0=0$. A representative of the projected curve in the projective plane is
\begin{equation}\label{eq:project}
 w(x)=x^{-1}(\ee^{t_1x}-1,\ee^{t_2x}-1,\ee^{t_3x}-1)\T ,
\end{equation}
extended analytically at zero. Any three prescribed conditions on plane linear forms are independent, allowing clustered derivatives and up to two conditions at either end. Lifting the form to four variables adds the condition of passing through the projection center. At the center itself the factor $x^{-1}$ just advances the derivative orders by one. Independence follows from Section~\ref{sec:compact}.

\begin{lemma}[Sixth Wronskian]\label{lem:wr}
For \eqref{eq:gaps}, the Wronskian of $w_iw_j$, $1\le i\le j\le3$ in lexicographic order, is strictly negative on $\RR$.
\end{lemma}
\begin{proof}
Let $F$ be the Wronskian after replacing $w$ by $xw$. Thus $F=x^{12}\Wr(w_iw_j)$. Use the ten pair sums $\lambda_{ij}=\tau_i+\tau_j$, $0\le i\le j\le3$, now in lexicographic order of the pairs. Let $\delta_{ij}$ denote the corresponding coordinate row, and form the six-row matrix with rows
\[
                   M_{ij}=\delta_{ij}-\delta_{0i}-\delta_{0j}+\delta_{00}
                   \qquad(1\le i\le j\le3).
\]
For a set $S$ of six columns let $h_b$ be four minus the number of occurrences of index $b$ in $S$, counting a repeated index twice. Cauchy--Binet gives
\begin{equation}\label{eq:wr}
 \ee^{-4x\sum_i\tau_i} F(x)=\sum_h D_h\ee^{-x h\cdot\tau},
 \qquad D_h=\sum_{S:\,h(S)=h}\det M_S\,\Delta(\lambda_S).
\end{equation}
The order in the Vandermonde is the inherited column order. Of the $210$ minors, $141$ are nonzero and give precisely the $35$ tuples $h\ge0$ of sum four.

For each $\sigma=-1,1$, put $\mu_h=\sigma h\cdot\tau$ and fix the ordering $h_0,\ldots,h_{34}$ by increasing value of $\mu_h$ when $(a,d,e)=(100,18,10)$. Here
$\tau=(0,a+e,2a+d+2e,3a+2d+4e)$. Use the recurrence
\begin{equation}\label{eq:wrrec}
 D_h^{(0)}=D_h,\qquad B_j=\sum_h D_h^{(j)},\qquad
 D_h^{(j+1)}=(\mu_h-\mu_{h_j})D_h^{(j)}.
\end{equation}
The finite coefficient check in Appendix~\ref{app:wr} gives $B_0=\cdots=B_{11}=0$ and $B_j<0$ on the positive octant for $12\le j\le34$. In particular
\begin{equation}\label{eq:wrcentral}
 \frac{B_{12}}{12!}
 =\frac{\Delta(\tau)^4}{288}
       (t_1+t_2-t_3)(t_1-t_2+t_3)(-t_1+t_2+t_3)<0 .
\end{equation}
For $s\ge0$ write $F_j(s)=\sum_hD_h^{(j)}\ee^{\mu_h s}$. We have $F_{35}=0$, $F_j(0)=B_j$ and $(\partial_s-\mu_{h_j})F_j=F_{j+1}$. Integrating with a positive integrating factor from the last equation backwards yields $F_0(s)<0$ for $s>0$. This reasoning works regardless of the numerical ordering of the actual $\mu_h$. The two signs cover both half-lines in \eqref{eq:wr}. At the origin the Wronskian is $B_{12}/12!$ by the vanishing of the preceding derivatives.
\end{proof}

\subsection{Osculating conics and the left endpoint}

Denote the limiting projected points by $A_-,A_+$. At the left end use $\ee^{px}$ as local coordinate, at the right end $z=\ee^{-rx}$ after dividing the original homogeneous vector by $\ee^{t_3x}$. The homogeneous expansions start with the formal arcs of Section~\ref{sec:compact}. Their remainders are powers of the local variable of exponent greater than one, so a first derivative extends continuously at each end.

Take the tangent at $A_+$ as the line at infinity, and use as first affine coordinate $s$ the ratio of another line through $A_+$ to this tangent. By independence of three linear conditions, the denominator never vanishes on the finite arc or at $A_-$. The derivative of the ratio is nonzero there as well. Indeed a vanishing derivative would give a line through $A_+$ tangent at another point. After orienting the two coordinates the curve is
\[
                       W(s)=(1,s,y(s)),\qquad y''(s)>0
\]
in the open interval. Here the three-function Wronskian is nonzero, and the left endpoint is a finite coordinate $A$ with $y'$ continuous up to $A$. Nonsingularity of a Wronskian on the open arc is preserved by regular reparametrization, common nonvanishing factors and changes of basis.

At each interior $s$, Lemma~\ref{lem:wr} gives a unique conic $Q_s$ up to scale with contact of order at least five. The order is exactly five. One may choose it smoothly by the maximal minors of the first five derivative rows. Put
\[
            L_s(W(t))=y(t)-y(s)-y'(s)(t-s).
\]
The space of conics with order at least four has basis $Q_s,L_s^2$, since $L_s^2$ has order exactly four. Differentiating the four vanishing conditions shows that $\partial_s Q_s$ lies in this space. Differentiating the fifth shows that the coefficient of $L_s^2$ is nonzero. A scalar integrating factor removes the $Q_s$ component, and a choice of sign gives
\begin{equation}\label{eq:osculation}
                         \partial_s Q_s=c(s)L_s^2,\qquad c(s)>0.
\end{equation}
For $A<t<s$, integration from $t$ to $s$ yields
\begin{equation}\label{eq:ratio}
 \frac{Q_s(W(t))}{L_s(W(t))^2}
       =\int_t^s c(b)\left(\frac{L_b(W(t))}{L_s(W(t))}\right)^2\,\dd b.
\end{equation}
The ratio is positive with strictly negative derivative in $t$. Indeed
\[
 L_b(W(t))=\int_t^b(v-t)y''(v)\,\dd v,\qquad
 \partial_t\log L_b(W(t))=-\frac{\int_t^b y''(v)\,\dd v}{L_b(W(t))}.
\]
The $y''$-weighted mean of $v-t$ increases strictly with $b$. Thus each ratio in the integrand has negative derivative for $t<b<s$, and the lower-limit term is zero. On any fixed $[b_1,b_2]\subset(A,s)$, the integrand and its negative derivative remain bounded away from zero as $t\downarrow A$. This follows from continuity of $y'$ and the same strict mean comparison at the endpoint. The left side extends differentiably with nonzero denominator. Its value is positive and its derivative strictly negative at $A$.

\subsection{An endpoint zero count}

\begin{lemma}\label{lem:conic}
A nonzero plane quadratic form on the projected curve has at most five zeros counted with multiplicity, allowing up to two initial conditions at either endpoint.
\end{lemma}
\begin{proof}
Let $\mathcal S_6$ be the space of plane quadratic forms, and let $\mathcal S_5,\mathcal S_4$ impose first the left endpoint value and then also its first derivative as zeros. The first five derivative rows (starting at order zero) at each interior point are independent on $\mathcal S_5$, since $Q_s$ does not vanish at $A$. The first four rows are independent on $\mathcal S_4$, since no nonzero combination of $Q_s,L_s^2$ can have zero value and derivative there, by \eqref{eq:ratio}.

Let $F$ be the left tangent and $G_1$ another line through $A_-$. Form the nested spaces
\[
 \mathcal S_1=\Span(F^2),\qquad
 \mathcal S_2=\Span(F^2,FG_1),\qquad
 \mathcal S_3=F\cdot\{\text{all linear forms}\}\subset\mathcal S_4 .
\]
Independence of three linear conditions gives nonzero Wronskians for these first three spaces. In particular $F$ is nonzero on the finite arc and $(G_1/F)'$ has no interior zero. Extend the ordered basis to $f_1,\ldots,f_6$ respecting the flag. Every initial Wronskian is nonzero on the open arc. The identity
\[
 \Wr\big((f_2/f_1)',\ldots,(f_{j+1}/f_1)'\big)
       =\Wr(f_1,\ldots,f_{j+1})/f_1^{j+1}
\]
follows by factoring a common multiplier and expanding along the column of the constant function. Dividing by the first function, differentiating, and applying Rolle's theorem inductively bounds the number of interior zeros of a nonzero member of $\mathcal S_{6-k}$ by $5-k$.

For clarity, include the right endpoint in this induction using the local parameter
\[
                             z=\ee^{-rx}.
\]
We can differentiate with respect to $z$ throughout the open arc. At $z=0$, $F^2$ is nonzero, and $\dd(G_1/F)/\dd z$ is continuous and nonzero by independence of the right value and tangent together with the left value. Ratios of homogeneous forms of the same degree are regular to first order here even though the preceding affine chart used the right tangent as its line at infinity. A single endpoint zero counts by continuity in the first Rolle step. If both right conditions hold, the derivative of $f/F^2$ in $z$ retains a zero at $0$. Division by $\dd(G_1/F)/\dd z$ preserves that zero, for which only continuity is needed in the next step. Subsequent steps require only interior derivatives. Thus the right conditions count towards the same bound $5-k$ after $k$ left conditions have been imposed.
\end{proof}

\begin{corollary}[Exclusion of a vertex]\label{cor:vertex}
A rank-three matrix satisfying at least eight conditions with $k,l\le2$ cannot have kernel spanned by any $\vct(x_0)$ or by $e_0,e_3$.
\end{corollary}
\begin{proof}
At a finite vertex the quadratic form factors through the projection. Passing to \eqref{eq:project} removes a factor $(x-x_0)^2$ up to a nonzero scalar change of coordinates, losing at most two conditions. The plane form would satisfy at least six, contrary to Lemma~\ref{lem:conic}. At an endpoint vertex deletion of its coordinate leaves only six exponential terms. At most the two conditions at that end are lost, so the exponential zero bound, with the opposite endpoint coefficients deleted if necessary, again gives a contradiction.
\end{proof}

\section{Seven effective conditions and a moving vertex}\label{sec:seven}

Suppose a rank-three $G$ has kernel $\Span(V_*)$. The first variation is
\begin{equation}\label{eq:first}
 \adj G=\eta V_*V_*\T,\qquad
 \dd\det_G(H)=\eta V_*\T H V_*,\qquad \eta\ne0 .
\end{equation}
We pair symmetric matrices by the trace product. Each prescribed coefficient or derivative is a linear functional on matrices. If the determinant is locally nonnegative at $G$ in a subspace cut out by such functionals, then $V_*V_*\T$ is in their span. If the subspace has dimension one and is spanned by $G$, this conclusion already follows from $V_*\T G V_*=0$.

At a finite site use the Taylor series $f(s)=\vct(x+s)$, and at the ends use the formal arcs from Section~\ref{sec:compact}. Normalize functionals as Taylor coefficients of $f(s)\T H f(s)$. The \emph{effective length} of a site in a representation of $V_*V_*\T$ is one plus the highest order assigned a nonzero weight, or zero when no weight is used. We retain all orders below this length, including those with zero weight.

\begin{lemma}\label{lem:sevenbound}
Suppose $G$ satisfies at least eight conditions with at most two at either end. If $V_*V_*\T$ is represented by a subset of these conditions, the sum $m$ of the effective lengths is at least seven.
\end{lemma}
\begin{proof}
Form a four by $m$ matrix $E_*$ from the retained Taylor columns. The representation is
\[
                  V_*V_*\T=E_* A_* E_*\T .
\]
At a site of length $h$ with weights $\lambda_0,\ldots,\lambda_{h-1}$ the corresponding diagonal block of $A_*$ has $(i,j)$ entry $\lambda_{i+j}$ for $i+j<h$ and zero otherwise, numbering from zero. Its antidiagonal entries equal $\lambda_{h-1}\ne0$, so $A_*$ is invertible. Initial-condition independence on linear forms gives $\rk E_*=\min(4,m)$. The rank inequality for products gives
\[
                      1\ge 2\min(4,m)-m .
\]
Thus $m=1$ or $m\ge7$. The first would make the vertex a point of the curve or an endpoint, excluded by Corollary~\ref{cor:vertex}.
\end{proof}

\begin{lemma}[The equality case]\label{lem:cubic}
Suppose $m=7$ in Lemma~\ref{lem:sevenbound}, with all seven retained conditions imposed on $G$. The seven conditions, including their prescribed jets, lie on a real twisted cubic containing $[V_*]$. The space of quadrics satisfying them is spanned by a real one-parameter family of rank-three cones through $G$. Their vertices traverse the whole twisted cubic.
\end{lemma}

\begin{proof}
Let $h_i$ be the positive effective lengths. Work in the seven-dimensional algebra
\[
       \cA=\prod_i\RR[s]/(s^{h_i}).
\]
Use $f$ for the vector of the four coordinate functions in $\cA$. The weights give a linear functional $\ell$ with $\ell(ff\T)=V_*V_*\T$. Its pairing $(a,b)\mapsto\ell(ab)$ is nondegenerate by the antidiagonal calculation. Define
\[
 \cV=\{c\T f:c\in\RR^4\},\qquad
 \cU=\{c\T f:c\T V_*=0\}.
\]
Then $\dim\cV=4$, $\dim\cU=3$ and $\cU=\cV^\perp\subset\cV$.

Restriction of $\cU$ to any three initial conditions is an isomorphism. Indeed, take initial lengths $b_i$ with $\sum b_i=3$ and suppose $u\in\cU$ vanishes to these orders. The value $\ell(uv)$ depends only on $v$ modulo the initial lengths $h_i-b_i$. They sum to four, so $\cV$ realizes every such prescription. Orthogonality to $\cV$ therefore makes $u$ orthogonal to all of $\cA$, forcing $u=0$.

In three independent coordinates annihilating $V_*$, the equation of $G$ is a nonsingular conic. Its equation holds in $\cA$ because $G$ satisfies the retained conditions. At each site its three coordinates have a nonzero real value vector by the preceding restriction property. Thus the conic has a real point. Put the equation in the form $y_0y_2=y_1^2$, choosing its point at infinity outside the finitely many site values. Since $y_0$ is a unit, the substitution $t=y_1/y_0$ gives
\[
                      \cU=g\,\Span(1,t,t^2)
\]
for a unit $g$. The values $t_i$ at different sites are distinct, and the linear coefficient of $t$ is nonzero at every site of length at least two. A failure of either assertion would make two initial restrictions dependent. Consequently
\[
              \cA\simeq\RR[t]\big/\left(\prod_i(t-t_i)^{h_i}\right).
\]
In each local ring the powers of $t-t_i$ give a triangular basis, and the isomorphism follows by the Chinese remainder theorem.

Let $\ell_6$ extract the coefficient of $t^6$ in the degree-at-most-six remainder. Its product pairing is nondegenerate, as is seen by multiplying a nonzero remainder of degree $j$ by $t^{6-j}$. There is a unit $z$ with $\ell(gb)=\ell_6(zb)$ for all $b\in\cA$. Indeed the pairing on the left is nondegenerate, so multiplication by $z$ must be invertible. Orthogonality to $\cU$ and dimension now give
\[
                      \cV=z^{-1}\Span(1,t,t^2,t^3).
\]
Since $\cU\subset\cV$, the remainder of $zg$ has degree at most three. Multiplying this remainder by $t^2$ cannot invoke reduction modulo the degree-seven polynomial, yet the product must still have degree at most three. Thus $zg$ has degree at most one.

In suitable real coordinates the original seven jets therefore agree projectively with jets of
\begin{equation}\label{eq:twisted}
              [b^3:b^2a:ba^2:a^3],\qquad [a:b]\in\RP^1 .
\end{equation}
Multiplication by the unit $z$ and local changes of parameter with nonzero linear term preserve the initial vanishing conditions. Hyperplanes through $[V_*]$ correspond to all binary cubics divisible by the linear homogenization of $zg$, with a root at infinity if $zg$ is constant. Their common point is the point of \eqref{eq:twisted} at this root. Hence $[V_*]$ lies on the cubic.

Any quadric through the seven conditions restricts on the cubic to a binary sextic with at least seven zeros counted with multiplicity. It thus vanishes identically. In coordinates $X_0,\ldots,X_3$ on the space of \eqref{eq:twisted}, consider the equations
\begin{equation}\label{eq:cones}
          (bX_1-aX_0)(bX_3-aX_2)-(bX_2-aX_1)^2=0 .
\end{equation}
The three linear factors used here are independent for every $[a:b]$, and their common kernel is the point in \eqref{eq:twisted}. These are rank-three cones. The coefficients of $a^2,ab,b^2$ in \eqref{eq:cones} are independent quadrics, so the family spans the three-dimensional space of solutions. For a specified vertex on the cubic the projection from it is a conic, as is also seen by cancelling the common linear factor of the projected coordinates. Its quadratic equation is unique up to scale. Thus the original $G$ is itself in the family.
\end{proof}

\section{The determinant under nine conditions}\label{sec:nine}

\begin{proposition}\label{prop:nine}
Assume \eqref{eq:region} and \eqref{eq:gaps}. For every nine-point configuration with $0\le k,l\le4$, the solution has positive determinant except when $\max P=0$ and all nine nodes coincide at a finite point. In that case the determinant is zero.
\end{proposition}

\subsection{Complete contact and the lag polynomial}

Write $\Delta(\tau)=\prod_{0\le i<j\le3}(\tau_j-\tau_i)$. Suppose $0\le k,l\le2$ and all $9-k-l$ finite nodes coincide. Translate this point to zero. Put $I=\{k,\ldots,9-l\}$. A choice of coefficients is
\begin{equation}\label{eq:lagrange}
 c_i=\left(\prod_{j\in I,\ j\ne i}(m_i-m_j)\right)^{-1}
 \quad(i\in I),\qquad c_i=0\quad(i\notin I).
\end{equation}
Indeed $\sum_i c_i m_i^b=0$ for $0\le b\le8-k-l$ by extracting the highest coefficient in Lagrange interpolation. Let $L_{kl}$ be the positive common denominator of the determinant terms in the convention of Appendix~\ref{app:contact} and let $N_{kl}=L_{kl}\det G$. Let $\widetilde P$ be \eqref{eq:quartic} with all three lags doubled.

\begin{lemma}\label{lem:contact}
In \eqref{eq:gaps} one has the identity
\begin{equation}\label{eq:contact}
       7\cdot 2^{20}N_{00}=\Delta(\tau)^2\Disc_Y\widetilde P.
\end{equation}
Under the additional assumption \eqref{eq:region},
\begin{equation}\label{eq:truncated}
 N_{kl}>0\quad(1\le k+l,\ 0\le k,l\le2),\qquad
 \Pi:=\prod_{j\in\{0,1,3,5\}}\left|1-\frac{q^2}{(m_4-m_j)^2}\right|>1 .
\end{equation}
\end{lemma}
\begin{proof}
The determinant expansion and the finite integer proof of the strict inequalities are in Appendices~\ref{app:contact} and~\ref{app:cover}. The identity is homogeneous of degree $36$. The inequalities use a subdivision of the two-dimensional space of gap ratios and include the equality boundary of \eqref{eq:region}.
\end{proof}

In particular Lemma~\ref{lem:disc} and the proof there show that the only singular complete contact in this range is the one in Proposition~\ref{prop:nine}.

\begin{lemma}\label{lem:rolle}
Let $0\le k\le2$. A nonzero sum supported on $m_k,\ldots,m_6$ with at least $5-k$ real zeros counted with multiplicity satisfies
\begin{equation}\label{eq:rolle}
                         c_4^2-4c_2c_6>0
\end{equation}
provided \eqref{eq:gaps} and \eqref{eq:region} hold.
\end{lemma}
\begin{proof}
At most one of the available coefficients can vanish by the zero bound. This proves the assertion if $c_2c_6\le0$. Otherwise set $L(s)=\prod_{k\le j\le6,\ j\ne2,4,6}(s-m_j)$. Each factor of $L(\partial_x)$ loses at most one zero by Rolle's theorem applied after division by the corresponding exponential. The three retained exponents are spaced by $q$. At least one zero remains, so there is a $z=\ee^{qx}>0$ with
\[
 c_2L(m_2)+c_4L(m_4)z+c_6L(m_6)z^2=0 .
\]
Exactly two of the deleted exponents are between $m_2,m_6$. The discriminant gives $c_4^2\ge4c_2c_6\Pi_k$, where $\Pi_k$ omits the factors of $\Pi$ with $j<k$. Each omitted factor lies in $(0,1)$, so $\Pi_k\ge\Pi>1$.
\end{proof}

For the remaining endpoint counts in Proposition~\ref{prop:nine}, expansion of \eqref{eq:layout} gives
\begin{equation}\label{eq:outer}
 \det G=\begin{cases}
 c_4^2c_5^2 & k=4\text{ or }l=4,\\
 (c_3c_7-c_4c_5)^2 & k=3,\ l\le3,\\
 c_5^2(c_4^2-4c_2c_6) & l=3,\ k\le2 .
 \end{cases}
\end{equation}
The retained coefficients alternate, so the first two expressions are strictly positive even if $c_7=0$ in the second. The third is positive by Lemma~\ref{lem:rolle}. These statements hold for every arrangement of finite nodes.

\subsection{A uniform starting estimate}

\begin{lemma}\label{lem:fourterms}
At the lags \eqref{eq:seed} every configuration of nine finite nodes has positive determinant.
\end{lemma}
\begin{proof}
Use proportional lags $(1,2+\delta,3+3\delta)$ with $\delta=1/1000$. Put
\[
 D_i=\prod_{j\ne i}|m_i-m_j|^{-1},\quad
 \omega_i=D_i/D_4,\qquad c_i=(-1)^i\omega_i b_i.
\]
The alternating signs, a translation of $x$ and a common scale allow $b_i>0$ and $b_4=b_5=1$.

For any retained set of exponents apply $\prod_{j\text{ deleted}}(\partial_x-m_j)$. By Rolle's theorem a sum of $h$ retained terms still has at least $h-1$ real zeros. Its coefficients are the original $b_i$ times the signed reciprocal difference products for the retained set, up to a common factor. For three retained exponents $A<B<C$, index the $b$'s temporarily by exponent. At any zero $z$ we have
\[
 b_B=\frac{C-B}{C-A}b_A\ee^{(A-B)z}
      +\frac{B-A}{C-A}b_C\ee^{(C-B)z}
 \ \ge\ b_A^{(C-B)/(C-A)}b_C^{(B-A)/(C-A)}.
\]
The weighted geometric mean cancels the exponential factors. Thus the piecewise-linear interpolant of $\log b_i$ at $m_i$ is concave. The two adjacent central heights are zero, so all $b_i\le1$, $b_2\le b_3$ and $b_7\le b_6$.

Write $L=b_6$, $R_1=b_3$, $K=LR_1$ and $t=b_7/b_6$. Reverse the four retained exponents $m_7,m_6,m_4,m_3$ by changing $x$ to $-y$ and subtract the smallest new exponent. They become $0,\delta,\delta+u_1,\delta+u_1+v_1$ for $u_1=1+\delta$, $v_1=1$. The resulting sum is proportional to
\[
\begin{aligned}
 f(y)&=A_1tL-L\ee^{\delta y}+\delta C_1\ee^{(\delta+u_1)y}
                -\delta E_1R_1\ee^{(\delta+u_1+v_1)y},\\
 A_1&=\frac{u_1(u_1+v_1)}{(u_1+\delta)(u_1+v_1+\delta)}<1,\quad
 C_1=\frac{u_1+v_1}{(u_1+\delta)v_1},\quad E_1=\frac{u_1}{(u_1+v_1+\delta)v_1}.
\end{aligned}
\]
Now $f'/(\delta\ee^{\delta y})=-L+(u_1+v_1)\ee^{u_1y}/v_1-u_1R_1\ee^{(u_1+v_1)y}/v_1$ increases up to $X=R_1\ee^{v_1 y}=1$ and decreases thereafter. Three zeros of $f$, counted with multiplicity, force its last zero to be at or to the right of this maximum. At this zero $y\ge0$. Divide by $\ee^{\delta y}$ and multiply by $R_1$ to get
\[
 K(1-t)\le \delta R_1^{1-u_1/v_1}X^{u_1/v_1}(C_1-E_1 X).
\]
For $K\ge\delta$ use $R_1^{-\delta}\le1000^\delta<2$ and the maximum $(1+v_1/(u_1+\delta))^{u_1/v_1}/(u_1+\delta)<4$ of the last two factors together. For $K<\delta$ use $K(1-t)\le K$ directly. In both cases $K(1-t)\le0.008$.

At these rational gaps, $\omega_5\ge1$, $\omega_3\omega_7/\omega_5>0.562$ and $\omega_2\omega_6<0.563$. The matrix entries using indices $0,1,8,9$ have modulus below $0.00011$, and every entry has modulus below $1.51$ (Appendix~\ref{app:seed}). Setting the four indicated coefficients to zero leaves $(c_3c_7-c_4c_5)^2-4c_2c_6c_5^2$. The permutation expansion therefore gives
\begin{equation}\label{eq:seedbound}
\begin{aligned}
 \frac{\det G}{\omega_5^2}
 &\ge (1+0.562(K-0.008))^2-4(0.563)K-24(0.00011)(1.51)^3\\
 &\ge\frac{10295582461}{62500000000}>0.16.
\end{aligned}
\end{equation}
The quadratic is decreasing on $[0,1]$, so the second line is its value at $K=1$.
\end{proof}

\subsection{Excluding a first singularity}

\begin{proof}[Proof of Proposition~\ref{prop:nine}]
At \eqref{eq:seed}, any allowed endpoint configuration is a limit of finite configurations by sending the corresponding nodes to the two ends. Keep the other nodes fixed and use the limiting row spaces in Lemma~\ref{lem:compact}. Uniqueness up to scale gives nonnegative determinant at the limit.

Fix lags at which every nine-point determinant is nonnegative. Suppose a singular member has $s\ge2$ distinct finite sites. By \eqref{eq:outer} we have $k,l\le2$. Lemma~\ref{lem:rankthree} gives rank three. Represent $V_*V_*\T$ by the nine constraints as in Section~\ref{sec:seven}. Move one site of multiplicity $b$ with all its copies, choosing the coefficients smoothly in a projective chart. The derivative of the determinant is zero by nonnegativity. On differentiating the moving conditions, all but the highest have zero derivative on the varying matrix, while the highest gives a nonzero multiple of $-f_G^{(b)}$ at that site. This derivative cannot vanish since a tenth condition is independent. The fixed functionals vanish on the variation. Formula \eqref{eq:first} now forces the weight at the highest order of this site to be zero.

Repeating at every finite site yields $7\le m\le9-s$ by Lemma~\ref{lem:sevenbound}. Thus $s=2$ and $m=7$. Retain the seven conditions obtained by removing the last order at each of the two finite sites. There are at least $7-k-l\ge3$ retained finite entries. Lemma~\ref{lem:cubic} gives a family of singular matrices through $G$ satisfying these seven conditions. Divide out the corresponding fixed finite zero factors. The two residual roots are simple and real at $G$ and persist locally by the implicit function theorem. Pick a site with a retained zero. The functional restoring its removed order is independent of the seven conditions. It cannot vanish identically on \eqref{eq:cones}, since the family spans their solution space. Its restriction is a nonzero binary quadratic. Thus an arbitrarily small perturbation in that family moves the residual root off the fixed site. We obtain a singular nine-point configuration with at least three distinct finite sites, contradicting $s\le2$.

It follows that nonnegativity at all configurations implies strict positivity apart from the complete contact already classified in Lemma~\ref{lem:contact}. On the strict lag region, simultaneous positivity is open by Lemma~\ref{lem:compact}. Otherwise a sequence of nonpositive solutions at approaching lags would have a nonzero nonpositive limit at an allowed configuration. It is also closed there, since fixing any one configuration and taking limits first gives nonnegativity, to which the preceding argument applies. Lemma~\ref{lem:fourterms} and the endpoint limit start the continuation. Lemma~\ref{lem:geometry} carries it to every strict point and gives nonnegativity at the boundary. The same argument at the boundary leaves exactly the exception stated.
\end{proof}

\section{From nine conditions to the eight-point pencil}\label{sec:eight}

Fix $0\le k,l\le2$ and $n=7-k-l$ finite zeros counted with multiplicity. The matrices satisfying these seven conditions form a three-dimensional space $\nsp$. In its projective plane define
\begin{equation}\label{eq:omega}
                \Omega=\{[G]\in\mathbb P(\nsp):(-1)^{n+1}c_kc_{9-l}>0\}.
\end{equation}
The signs at the two ends determine the parity of the total finite multiplicity. That multiplicity is between $n$ and $n+2$. Hence on $\Omega$ it is exactly $n+1$. Conversely, if a form has exactly eight conditions including its endpoint conditions, dropping one copy of a finite zero puts the form in the corresponding $\Omega$. This replaces a free real zero, which might escape to infinity, by a condition on two linear coordinates.

\subsection{The initial projective planes}

Start with \eqref{eq:seed} and put all $n$ finite zeros at zero. Let $a_0=m_k$, $b_0=m_{9-l}$. The solutions are exactly \eqref{eq:lagrange} multiplied entrywise by $F(m_i)$ for a polynomial $F$ of degree at most two. This follows from the same interpolation identity and dimension three. In \eqref{eq:omega} the two endpoint values of $F$ have opposite signs. A unique normalization has
\[
 F(m)=(b_0-m)x-(m-a_0)(1-x)+y(b_0-m)(m-a_0),
      \quad 0<x<1,\quad y\in\RR.
\]
Call the determinant $U_x(y)=Ay^4+By^3+Cy^2+Dy+E$, using local coefficient names. The following rational computations are specified in Appendix~\ref{app:seed}. For all nine choices of $k,l$, the leading coefficient $A$ is a positive constant and $3B^2<8AC$ at $x=1/2$. Put
\[
 I=12AE-3BD+C^2,\qquad
 J=72ACE+9BCD-27AD^2-27B^2E-2C^3.
\]
At $x=z/(1+z)$ the coefficients of
\begin{equation}\label{eq:Ux}
            (1+z)^{12}(4I^3-J^2)=27(1+z)^{12}\Disc_y U_x
\end{equation}
are strictly positive precisely in degrees
$2\one_{\{k=2\}}\le i\le12-2\one_{\{l=2\}}$ and zero otherwise. Thus the discriminant is positive throughout $0<x<1$. At $x=1/2$ strict convexity excludes four real roots and the discriminant excludes exactly two. No root can coalesce or escape to infinity at an interior parameter. Consequently the whole initial $\Omega$ has positive determinant.

\subsection{Two special boundary lines}

Vary the lags along a path from the initial point in the region of Lemma~\ref{lem:geometry} and move the $n$ finite nodes continuously to their desired positions. Divided differences give continuous constraint spaces even at crossings. The two extreme coefficients on $\nsp$ are independent, since imposing their vanishing adds two independent conditions. Locally they can be used with a third coordinate to identify the projective planes and keep \eqref{eq:omega} fixed.

\lead{The left line when $k=2$}
On $c_2=0$ the determinant is $H_0^2$ with $H_0=c_3c_7-c_4c_5$. On this projective line $H_0$ has signs $+,-,+$ at $c_3=0$, $c_5=0$, $c_{9-l}=0$, respectively. Indeed deleting one further coefficient leaves a unique alternating vector on the remaining exponents. The homogeneous quadratic therefore has two distinct simple real projective roots, both with $c_3c_{9-l}\ne0$.

At either root Lemma~\ref{lem:rankthree} gives rank three, and a kernel vector is $(c_4,-c_3,0,0)\T$. In \eqref{eq:first} the only contribution within $\nsp$ is from the variation of $2c_2$, with a nonzero coefficient. The two simple roots can be followed locally and hence along the path. The derivative towards $\Omega$ is positive initially by positivity in the initial plane, and it cannot change sign. In local coordinates with inward coordinate $\rho$ the determinant is the boundary square plus $\rho$ times a continuous positive function near each root. This proves strict interior positivity there, also for nearby path parameters.

\lead{The right line when $l=2$}
On $c_7=0$ the determinant is $c_5^2(c_4^2-4c_2c_6)$. Lemma~\ref{lem:rolle} applies since $n=5-k$. The only boundary zero is $c_5=c_7=0$, with $c_kc_6\ne0$. Write $A_3$ for the leading three by three block of $G$ and $B_2$ for the leading two by two block of $\adj A_3$. Throughout this plane
\[
                   \det G=-(c_5,c_7)B_2(c_5,c_7)\T .
\]
At the zero, rank three implies $\det A_3\ne0$ and the cofactor identity gives $\det B_2=2c_6\det A_3\ne0$. Imposing $c_5=c_7=0$ adds independent conditions, so the two coefficients give local coordinates in an affine chart. Initially the quadratic term is nonnegative on the inward half-plane. By evenness it is nonnegative in all directions and nondegeneracy makes it positive definite. It remains positive definite at the moving zero along the path. Continuity in the two local coordinates gives strict positivity on the interior near that zero, uniformly for nearby path parameters.

\subsection{Continuation in the projective plane}

\begin{proof}[Proof of Theorem~\ref{thm:8}]
We show $\det G>0$ on every $\Omega$ by descending induction on $k+l$ from four. At a point of a boundary line, a new endpoint condition has been imposed. When both endpoint counts stay at most two, there are now eight conditions. If there is one further zero or an extra vanishing extreme coefficient, Proposition~\ref{prop:nine} gives strict positivity since there is an endpoint condition. Otherwise drop one finite zero and use the induction hypothesis at the increased endpoint count. The intersection of the two lines also falls under Proposition~\ref{prop:nine}. When one count reaches three the local arguments above apply. For $k=l=2$ these special lines and their intersection suffice to start the induction.

Suppose the determinant is nonnegative on $\Omega$ and vanishes at an interior point. By \eqref{eq:first} the vertex functional is in the span of the seven fixed constraints. Lemma~\ref{lem:sevenbound} makes the effective length exactly seven. By Lemma~\ref{lem:cubic}, through this point there is a family \eqref{eq:cones} of singular forms in the same plane. Move the vertex along its real projective parameter circle towards any one of the fixed finite sites. A first contact with the boundary would give interior singular points approaching a boundary zero, contrary to the local positivity just proved. If the path stays inside $\Omega$, the terminal matrix has eight conditions and its vertex is a prescribed point of the exponential curve. This contradicts Corollary~\ref{cor:vertex}.

Along the parameter path positivity on all of $\Omega$ is closed, since limits give nonnegativity and the preceding argument excludes an interior zero. It is open as well. Otherwise a sequence of interior nonpositive points has a convergent subsequence in the locally identified projective plane. An interior limit contradicts positivity. A boundary limit contradicts either strict boundary positivity or the uniform local interior positivity. The initial planes therefore give the induction claim.

For eight prescribed finite nodes, an additional finite zero or vanishing end coefficient puts the form under Proposition~\ref{prop:nine}. Its only exception is complete finite contact of order nine with $\max P=0$. All other cases with exactly eight conditions are covered by \eqref{eq:omega}. Reflection gives the other component, as explained in Section~\ref{sec:compact}.
\end{proof}

The argument in Section~\ref{sec:pencil} now proves \textup{(iii)}$\Rightarrow$\textup{(ii)} of Theorem~\ref{thm:triple}. In particular the complete-contact exception cannot occur in a nonzero difference of spectral measures, which requires at least five distinct nodes. The implication \textup{(ii)}$\Rightarrow$\textup{(i)} follows from the definition of the decision problem.

\section{Equal readings with opposite realization decisions}\label{sec:counter}

We now prove the necessity of \eqref{eq:region}. The two spectral representations in the construction are symmetric. Only one allows nonnegative rates in orthogonal hidden coordinates. The other becomes a physical generator after a nonorthogonal similarity. All comparisons below keep the original three lags fixed.

\subsection{A uniform obstruction in physical coordinates}

Use $\phi,\psi$ from \eqref{eq:basis}. Set
\begin{equation}\label{eq:physical}
 U_0=[B\phi,B\psi,H],\qquad
 \cP_N(G)=U_0\diag(I_2,N)G\diag(I_2,N^{-1})U_0\T
 \quad(N\in\GL_2(\RR)).
\end{equation}
Here $G$ is a symmetric four by four matrix. Since $U_0\T U_0=I_4$ and $U_0\T\one=0$, these matrices have zero row and column sums. Their observations are independent of $N$. If $\cP_N(G)$ has nonnegative off-diagonal rates then the eigenvalues of $G$ are nonpositive, by similarity on $\one^\perp$ and the generator spectrum. Thus its curve satisfies \eqref{eq:promise}.

Set
\[
 \lambda=\frac{\sqrt5}{20},\quad g=\sqrt{40/3},\quad q_0=\frac{\sqrt{11}}{12},
 \qquad r_+=-7,\quad r_-=-43/6 .
\]
Take
\begin{equation}\label{eq:frozen}
\begin{aligned}
 G_\pm^0&=\M{-43/4&\lambda&g&0\\
             \lambda&-253/60&0&0\\
             g&0&-5&q_0\\0&0&q_0&r_\pm},\\
 O&=\frac1{\sqrt2}\M{1&1\\-1&1},\qquad
 L=\M{\sqrt3/3&\sqrt{33}/3\\\sqrt3/2&-\sqrt{33}/2},
 \qquad N_+=O\T,\quad N_-=L.
\end{aligned}
\end{equation}
In the three visible coordinates these matrices have $A=A(31/30,21/10,11/5)$ and coupling $F=[\eta f,0]$, where $f=E(1,1)\T$ and $\eta=2/\sqrt3$. In particular the coupling initially has rank one. Set $Q_\pm^0=\cP_{N_\pm}(G_\pm^0)$. Direct multiplication gives minimum off-diagonal rate $1/60$ for both. The first generator is symmetric, and the second is
\begin{equation}\label{eq:negative}
 Q_-^0=\frac1{120}\M{-423&127&202&2&92\\167&-623&2&42&412\\
 242&2&-489&221&24\\2&2&181&-689&504\\12&492&104&424&-1032}.
\end{equation}

\begin{lemma}\label{lem:margin}
For every $N\in O(2)$, at least one cross-pair rate of $\cP_N(G_-^0)$ is at most $-1/40$. The curve of $Q_-^0$ admits no reversible realization.
\end{lemma}
\begin{proof}
Write $n=Ne_1$ and swap states within pairs to make $n_i\ge0$. Let $a_0=31/30$ and $\nu_0=13/12$. In these coordinates the hidden off-diagonal entry is
\[
 \chi=\nu_0(1-\delta^2)\ \pm q_0(n_1^2-n_2^2),\qquad
 \delta=|n_1-n_2|.
\]
The two signs include both orientations. The four doubled rates in \eqref{eq:rates} are
\[
              a_0+\sigma\eta n_1+\tau\eta n_2+\sigma\tau\chi .
\]
If $\max n_i\ge0.94$, choose the sign of that component negative and average over the other sign. The smallest rate is at most $(a_0-0.94\eta)/2<-1/40$. Otherwise $\min n_i>0.34$ and $\delta<0.6$. We have
\[
 \chi-a_0+\eta\delta
 \ge \frac1{20}+\delta(\eta-\sqrt2q_0-\nu_0\delta)\ge\frac1{20}.
\]
Choosing opposite signs proves the bound. The span generated from the visible plane by powers of $G_-^0$ contains both hidden coordinates because $gq_0\ne0$. The completion argument of Section~\ref{sec:rates} therefore exhausts all symmetric candidates by these orthogonal changes.
\end{proof}

For symmetric $G_-$ with $\|G_--G_-^0\|_2<1/40$, the same orthogonal changes still leave a negative rate, since the norm bounds the perturbation of every matrix entry uniformly in $N$. Once the coupling has full rank, Proposition~\ref{prop:orbit} again exhausts all candidates. This uniform estimate is needed because an alternative realization is free to change the hidden coordinates.

\subsection{An analytic system of nine equations}

Write $E_{ij}$ for the four by four matrix units. With the given lags in their physical unit take $Q_\pm=\eps\cP_{N_\pm}(G_\pm)$, where
\begin{equation}\label{eq:plus}
 G_+=G_+^0+\eps^2\lambda g q_0 x(E_{24}+E_{42}).
\end{equation}
In the following system $a,d,p,b,\ell,z,c,r$ are local scalar unknowns unrelated to the gap parameters. The ninth unknown is $x$. We allow one entry $s$ to vary for later use and initially fix it at $1$. Define
\begin{equation}\label{eq:stretch}
\begin{aligned}
 \cZ&=\M{a&b&d&0\\b&c&\ell&z\\d&\ell&p&r\\0&z&r&s},
 &\nu&=(0,-1,1,2),\qquad \omega=(1,1/\lambda,g,gq_0),\\
 \Gamma&=(gq_0)^2(r_--r_+),
 &(G_--G_+)_{ij}&=\frac{\Gamma\eps^{4-\nu_i-\nu_j}}{\omega_i\omega_j}\cZ_{ij}.
\end{aligned}
\end{equation}
Only the last diagonal difference survives at $\eps=0$, giving the matrices \eqref{eq:frozen} for $s=1$.

For $\eps\ne0$ put $T_\eps=\diag(\omega_i\eps^{\nu_i})$ and $\cG_\pm=\eps T_\eps G_\pm T_\eps^{-1}$. These extend polynomially to zero,
\[
 \cG_+=\M{-43\eps/4&\eps^2\lambda^2&1&0\\
 1&-253\eps/60&0&x\\
 \eps^2g^2&0&-5\eps&1\\
 0&\eps^6(\lambda gq_0)^2x&\eps^2q_0^2&-7\eps},\qquad
 (\cG_--\cG_+)_{ij}=\frac{\Gamma\cZ_{ij}}{\omega_j^2}\eps^{5-2\nu_j}.
\]
Let $K_i^\pm(t)$ denote row $i$ of $\exp(t\cG_\pm)$. For $i,j\le2$ put $\delta=(0,1)$, $k=(1,\lambda)$. The integral difference formula for exponentials gives
\begin{equation}\label{eq:duhamel}
 \frac{(\ee^{t\eps G_-}-\ee^{t\eps G_+})_{ij}}
 {\Gamma\eps^{5+\delta_i+\delta_j}k_i k_j}
  =\int_0^t K_i^-(y)\cZ K_j^+(t-y)\T\,\dd y
  =:D_{ij}(t).
\end{equation}
Indeed $G_--G_+=\Gamma\eps^4 T_\eps^{-1}\cZ T_\eps^{-1}$ and the unscaled $G_\pm$ are symmetric. The right-hand side is analytic at $\eps=0$. The stationary part is fixed and both compressions are symmetric, so equality of the three readings for $\eps>0$ is equivalent to
\[
 D_{11}(t_i)=D_{12}(t_i)=D_{22}(t_i)=0,\qquad i=1,2,3.
\]

At zero the two $\cG$'s coincide and are strictly upper triangular in the order $2,1,3,4$. With $e_j(y)=y^j/j!$ their exponential has first two rows in the original order
\[
             K_1=(e_0,0,e_1,e_2),\qquad K_2=(e_1,e_0,e_2,e_3+x e_1).
\]
Since $e_i*e_j=e_{i+j+1}$, the limiting equations have left sides
\begin{equation}\label{eq:vanishing}
\begin{aligned}
 D_{11}&=a e_1+2d e_2+p e_3+2r e_4+s e_5,\\
 D_{12}&=b e_1+(a+\ell)e_2+(2d+z+xr)e_3+(p+xs)e_4+2r e_5+s e_6,\\
 D_{22}&=c e_1+(2b+2xz)e_2+(a+2\ell+x^2s)e_3\\
        &\hspace{10mm}+(2d+2z+2xr)e_4+(p+2xs)e_5+2r e_6+s e_7 .
\end{aligned}
\end{equation}

\subsection{The same quartic in the matching equations}

For each of the three entries apply the inverse of $(t_i^j)_{i,j=1}^3$ to its three values, a fixed invertible transformation for all $\eps$. At $\eps=0$ the transformed values are the coefficients in ascending order of the remainder of $D_{ij}(t)/t$ modulo $\prod_{i=1}^3(t-t_i)$. Stack the three blocks in the order $11,12,22$. This defines the limiting matrix
\[
                    M(x)(a,d,p,b,\ell,z,c,r,s)\T.
\]
Let $U$ be the leading seven by seven block of $M$ and $W$ its two by two Schur complement. Polynomial division followed by elimination gives
\begin{equation}\label{eq:Schur}
              \det U=1/72,\qquad W_{21}=-uvw/180,\qquad
              544320000\,\det W=P(60x-R).
\end{equation}
For example, if $A_1,A_2,A_3$ are the elementary symmetric functions of the three lags, use $t^3=A_1t^2-A_2t+A_3$ successively through degree six. The first seven equations solve in the indicated order with diagonal entries $1,1,1/6,1,1/2,1/6,1$. The bottom left entry of the remaining block is $(A_1^3-4A_1A_2+8A_3)/1440$. The supplement records all four entries so that the identity can be checked by substitution.

Suppose $Z>0$ and $\max P>0$. By Lemma~\ref{lem:disc}, the rightmost root $Y_*$ is simple and positive. Set $x_*=(R+Y_*)/60>0$. With $s=1$ the second Schur row solves for $r$ and the first then vanishes. Back-substitute in the first seven rows. The Jacobian with respect to the first eight variables and $x$ has determinant $(\det M)'(x_*)$. Indeed add to the final column the other eight columns weighted by this fixed solution. At $x_*$ the resulting column vanishes, so differentiating the determinant differentiates just that column. The derivative is nonzero by \eqref{eq:Schur}.

For all sufficiently small $\eps>0$, the analytic implicit function theorem gives simultaneous zeros of $D_{11}(t_i),D_{12}(t_i),D_{22}(t_i)$ for $i=1,2,3$ with these limiting values. For both matrices $G_\pm$ the visible-to-hidden block has determinant
\begin{equation}\label{eq:leading}
                   \eps^2\lambda g^2 q_0 x_*+O(\eps^3).
\end{equation}
This follows from \eqref{eq:plus}--\eqref{eq:stretch}. The nonzero coefficient gives full continuous-time coupling after the common factor $\eps$ is restored. Both physical matrices retain strict positivity of all off-diagonal rates, after division by $\eps$, by continuity at \eqref{eq:frozen}. The plus chain is symmetric and Lemma~\ref{lem:margin} excludes every reversible realization of the minus curve. We have obtained opposite answers at the same three exact readings.

\subsection{The equal-sum locus}

It remains to handle $Z=0$, which for ordered positive lags means $u=0$. Hence the lags are $v,w,v+w$ with $0<v<w$. Now
\[
 D=(4w^2-v^2)(w^2-4v^2),\qquad Y=60x-R,
\]
and direct specialization gives
\begin{equation}\label{eq:special}
 W_{11}=-(Y^2+D)/3600,\qquad W_{21}=0,\qquad
 W_{22}=(7Y^2-D)/151200 .
\end{equation}

\lead{Case $w>2v$}
Here $D>0$. Take $Y=\sqrt{D/7}$ and $s=1$. The first row determines $r$ since $W_{11}\ne0$, and the second diagonal entry has a simple zero. The preceding argument applies.

\lead{Case $w=2v$}
In this case we can match four positive lags. Take
\begin{equation}\label{eq:log}
               Q_\pm=v^{-1}\log(I_5+\delta Q_\pm^0)
\end{equation}
for sufficiently small $\delta>0$, using the power series at the identity. Row and column sums vanish, and $(v/\delta)Q_\pm\to Q_\pm^0$ gives strict positivity of the off-diagonal rates. The two matrices $G_\pm^0$ differ only in the fourth diagonal entry. A walk from the visible coordinates to this entry, using its loop and returning, has length at least five. Thus the visible blocks of the first four powers are the same. The binomial theorem gives the same readings at $v,2v,3v,4v$.

The symmetric representations on $\one^\perp$ are $v^{-1}\log(I_4+\delta G_\pm^0)$. In the coupling block of the logarithm before division by $v$, the four leading entries, in row order, are
\[
       \delta g,\quad -\delta^2gq_0/2,\quad
       -\delta^2\lambda g/2,\quad \delta^3\lambda g q_0/3 .
\]
Its determinant is $\delta^4\lambda g^2q_0/12+O(\delta^5)$. Both couplings have full rank. After scaling by $v/\delta$ the representations converge to \eqref{eq:frozen}, so the uniform exclusion for the minus curve persists. The chosen lags have remained fixed throughout.

\lead{Case $v<w<2v$}
Here $D<0$. Fix $r=1$ and solve for $s$. Modify \eqref{eq:plus}--\eqref{eq:stretch} only by setting
\[
        (G_+)_{22}=-259/60-\eps/3,\qquad
        (G_+)_{44}=-43/6,\qquad
        \Gamma=(gq_0)^2 .
\]
These changes preserve \eqref{eq:vanishing}. Set $Y=\sqrt{-D}$, $x_*=(R+Y)/60$ and $s_*=0$. Then $W_{11}=0$, $\partial_xW_{11}=-Y/30$ and $W_{22}=-D/18900$. By \eqref{eq:special} the reduced two-variable Jacobian in $x,s$ is invertible. Thus exact analytic solutions again exist. The margin for this case needs their first-order behavior.

Let $A_0=v+w$ and $B_0=vw$. The first seven unknowns at zero are, in order,
\begin{equation}\label{eq:back}
 \left(-\frac{B_0A_0}{12},\ \frac{B_0+A_0^2}{12},\ -A_0,\
 \frac{B_0A_0^2}{120},\ \frac{A_0(2B_0-A_0^2)}{60},\
 \frac{A_0^2-2B_0-Y}{60},\ \frac{B_0A_0(B_0-A_0^2)}{720}\right).
\end{equation}
Write $\cZ_*$ for this solution matrix, $N_0=\cG_\pm(0)$ and
\[
 E_+=\diag(\alpha,\gamma,p_0,r_0)=\diag(-43/4,-259/60,-5,-43/6),
 \qquad E_-=E_++\cZ_*e_4e_4\T .
\]
Here $e_4$ is the fourth coordinate vector. Holding the unknowns fixed, the matrices $E_\pm$ are the derivatives of $\cG_\pm$ at zero. The derivative of the integral in \eqref{eq:duhamel} is the visible block of
\begin{equation}\label{eq:series}
 \sum_{i,j,k=0}^3 e_{i+j+k+2}(t)
 \left[N_0^i E_- N_0^j\cZ_*(N_0\T)^k
       +N_0^i\cZ_*(N_0\T)^j E_+(N_0\T)^k\right].
\end{equation}
This follows by inserting the derivative in each exponential and convolving three powers. After the same remainder operation and elimination of the first seven rows, the last component is
\[
        \frac{-D(2\alpha+16\gamma+2p_0+r_0)-7Y^2(2\gamma+r_0)}{75600}.
\]
For this reduction use $A_1=2A_0$, $A_2=A_0^2+B_0$, $A_3=A_0B_0$ and $Y^2=-D$. The last reduced equation has zero partial derivative in $x$ at the solution. Dividing the displayed expression by $-W_{22}$ gives
\begin{equation}\label{eq:sprime}
          s'(0)=-(\alpha+\gamma+p_0-3r_0)/2=-43/60 .
\end{equation}

We check the physical signs before the common factor $\eps$. Substitution into \eqref{eq:physical} shows that the plus matrix at zero has just two zero edges, $14$ and $23$, and that the minus matrix has minimum off-diagonal rate $1/24$. In the plus matrix the parameter $a$ in \eqref{eq:macro} is now $a_{\rm vis}=\nu_0+\eps/6$. The two zero rates become $\eps/12+O(\eps^2)$ by \eqref{eq:rates}. Hence both physical generators have strictly positive off-diagonal rates. The leading coupling determinant \eqref{eq:leading} still applies.

For the minus matrix the changes in the visible and coupling blocks relative to the plus matrix are $O(\eps^2)$. The half difference of the hidden diagonal entries and the off-diagonal entry satisfy
\[
               \nu_-=\nu_0+43\eps/120+O(\eps^2),\qquad
               q_-=q_0+O(\eps),
\]
by \eqref{eq:sprime}. In every orthogonal orientation with $\max n_i\ge0.94$ one has $\nu_0-0.94\eta<0$, so a cross-pair rate remains negative. In the other orientations $\delta<0.6$ and $\eta-\sqrt2|q_-|-0.6\nu_->0$. The opposite-sign argument in Lemma~\ref{lem:margin} gives a rate at most
\[
             \tfrac12(a_{\rm vis}-\nu_-)+O(\eps^2)
                       =-23\eps/240+O(\eps^2)<0.
\]
The error is uniform over the orthogonal group. Restoring the common positive factor does not affect any sign. This finishes the last case of $Z=0$.

The final matched pairs for sufficiently small positive parameters have uniform stationary law, the required spectral properties, full continuous-time coupling and strictly positive physical off-diagonal rates. They agree at the prescribed lags but have opposite decisions for their entire curves. This proves \textup{(i)}$\Rightarrow$\textup{(iii)} and completes Theorem~\ref{thm:triple}.

\section{Minimum numbers of positive-lag readings}\label{sec:counts}

\subsection{A common negative instance for every pair of lags}

Consider $Q_8$ of \eqref{eq:Qell}. In a symmetric representation with $\bar F=\bar S^{1/2}$ the visible directions $\phi,\psi$ couple separately to the symmetric and antisymmetric hidden directions $(1,\pm1)\T/\sqrt2$. Keep the first channel fixed. The second channel has matrix and scalar response
\[
 \M{-48&\sqrt{128}\\\sqrt{128}&-72},\qquad
 g_0(t)=\theta\ee^{-rt}+(1-\theta)\ee^{-ut},\qquad
 r,u=60\mp4\sqrt{17},\quad \theta=\frac{72-r}{u-r}.
\]
Here $r,u$ are local decay rates. Given $0<t_1<t_2$, set $x=\ee^{-ut_1}$, $y=\ee^{-rt_1}$, $z=g_0(t_1)$ and $d=t_2/t_1$. The point $(z,g_0(t_2))$ lies on the chord between $x$ and $y$ of the strictly convex function $v\mapsto v^d$.

For each $0<x'<x$ move the left endpoint to $x'$. As the right endpoint increases from $z$ to $y$, the chord height at $z$ increases strictly from $z^d$ to a value above the original height. This follows from strict increase of secant slopes with either endpoint. There is a unique $y'\in(z,y)$ giving the same height, and it varies continuously with $x'$. Set $x'=\ee^{-u't_1}$, $y'=\ee^{-r't_1}$ and $\theta'=(z-x')/(y'-x')>\theta$. Strict Jensen gives $z>\ee^{-48t_1}$, so
\[
                 r<r'<48<u<u'.
\]
The quantity $m'=(1-\theta')r'+\theta'u'$ tends to $72$ as $x'\uparrow x$ and to infinity as $x'\downarrow0$. Choose $x'$ with $m'=80$. Define
\[
 p'=\theta'r'+(1-\theta')u',\qquad
 c'=(80-r')\sqrt{(1-\theta')/\theta'}.
\]
The first diagonal entry of the exponential of $t\sm{-p'&c'\\ c'&-80}$ is the mixture with these new rates and weights.

The new response minus the old one has zeros at $0,t_1,t_2$ and is eventually negative. The four-exponential zero bound makes all three zeros simple. Its derivative at zero is negative, so $p'>48$. If $c'\le\sqrt{128}$, adding the same large scalar to both matrix diagonals makes the matrices entrywise nonnegative and ordered, strictly on the diagonal. Comparison of the exponential series then makes the new response strictly smaller at all positive lags. Hence
\[
     \sqrt{128}<c'<\sqrt{128}\frac{80-r}{72-r}<15,\qquad
     p'=r'+\frac{(c')^2}{80-r'}<56.
\]

In \eqref{eq:macro} take $b=c=36$ and $a'=(p'-36)/2\in(6,10)$. The new hidden block has diagonal $-76$ and off-diagonal $4$. Take $\bar F'$ symmetric with eigenvalues $8\sqrt6,c'$ on the symmetric and antisymmetric directions, respectively. These choices give precisely the two required channel responses. The cross-pair tests reduce to $a'>4$ and $a'+4>8\sqrt6-c'$, which both hold. The singleton and within-pair rates are positive since $36>8\sqrt6$ and $76>a'+36$. This is a full-coupling symmetric generator matching $Q_8$ at both lags.

Run any deterministic two-reading strategy first on $Q_8$. Choose the matching positive instance for the selected pair, in sorted order. If the strategy stops early or repeats a lag, extend the selection to a pair. The reading history is identical, so the strategy makes the same decision on two curves with opposite answers. This proves the adaptive lower bound.

\subsection{A third reading chosen from two options}

Theorem~\ref{thm:triple} already gives a prescribed three-reading design. There is also an adaptive rule starting from arbitrary $h,2h$. Take a nonpositive symmetric representation $\mathcal L$ from Section~\ref{sec:rates}. Then $P_h=\exp(h\mathcal L)$ is a positive definite symmetric contraction. Its visible powers are $C(jh)$. In \eqref{eq:mom} temporarily use these powers as moments, writing $A=C(h)$ and $S_h=C(2h)-A^2$. If $S_h$ has rank two, read at $3h$ and recover the whole step operator up to hidden orthogonal coordinates by the block argument of Proposition~\ref{prop:orbit}. Its symmetric logarithm divided by $h$ recovers a continuous representation.

Under continuous full coupling $S_h$ cannot be zero. Otherwise $P_h$ and its logarithm would both be block diagonal. If $S_h=ff\T$ has rank one, then $Af$ cannot be parallel to $f$. Otherwise the visible part orthogonal to $f$ would be invariant for $P_h$ and its logarithm, leaving continuous coupling rank at most one. In this case read at $5h$.

Write the hidden products $L_1,L_2,L_3$ for $P_h$ as $p S_h,k S_h,j S_h$ respectively. This is possible because the off-diagonal block has rank one. From $C(5h)$ subtract the terms in \eqref{eq:mom} involving only $A,S_h$, expanding all lower moments by the same recursion. What remains is
\begin{equation}\label{eq:fifth}
 p(A^2 S_h+A S_h A+ S_h A^2+2S_h^2)
    +k(A S_h+ S_h A)+j S_h .
\end{equation}
Choose $x\perp f$ with $x\T Af\ne0$. Pair successively with $(x,x),(x,f),(f,f)$, subtracting each recovered term. The respective coefficients are $(x\T Af)^2$, $(x\T Af)\|f\|^2$ and $\|f\|^4$. They determine $p,k,j$.

In a hidden basis with coupling $[f,0]$, the hidden block has the form $\sm{p&q\\q&r}$ with $q\ge0$. If $q=0$, the last coordinate decouples in both $P_h$ and $\log P_h$, leaving continuous coupling of rank at most one. Thus $q>0$, $q^2=k-p^2$ and $r=(j-p^3-2pq^2)/q^2$. The logarithm on the subspace generated by the visible plane is determined up to hidden orthogonal coordinates. This determines the continuous curve. The recovery uses the full spectral assumption to ensure that a positive definite symmetric step operator exists.

\subsection{Four arbitrary prescribed lags can fail at rank one}

In both $G_\pm^0$ replace the visible block by $\diag(-21/2,-25/6)$. In \eqref{eq:macro} this changes $c$ from $11/5$ to $21/10$. In each physical generator the four directed rates between the second pair and the singleton decrease by $1/10$ and both rates within the second pair increase by $1/20$. The minimum off-diagonal rate remains $1/60$ and the cross-pair obstruction is unchanged. The direction $\psi$ is now independent. The response of $\phi$ is $[\exp(tJ)]_{11}$, where
\[
 J(\alpha,f,p,s,r)=\M{\alpha&f&0\\f&p&s\\0&s&r},
 \qquad (\alpha,f,p,s,r)=(-21/2,g,-5,q_0,r_\pm).
\]
The walk argument in Section~\ref{sec:counter} gives the same $(J^j)_{11}$ for both choices of $r$ when $j\le4$. Fix $r_+$ on the plus side and vary $\alpha,f,p,s$. The first four moments have a lower triangular Jacobian with diagonal $1,2g,g^2,2g^2q_0$ at the starting point. Indeed the moments after $\alpha$ are
\[
 \alpha^2+f^2,\qquad \alpha^3+2\alpha f^2+f^2p,\qquad
 (\alpha^2+f^2)^2+f^2(\alpha+p)^2+f^2s^2 .
\]

For any four distinct prescribed lags $t_i>0$, multiply each generator by a common $\eps$. Subtract $1$ from the four scalar responses and left-multiply this column by $[(t_i^j/j!)_{i,j=1}^4]^{-1}$, then divide entry $j$ by $\eps^j$. This transformation is invertible for $\eps>0$. It extends analytically to $\eps=0$ as the first four moments, since the remaining Taylor terms have order at least five before division. The implicit function theorem, varying only the four plus parameters, gives exact matching at all four prescribed lags for small $\eps>0$. The independent $\psi$ responses agree. The physical signs persist by continuity after removal of $\eps$, and both couplings have rank one. On the minus side the two visible vectors and the first two powers applied to the first vector span the four-dimensional space since $gq_0\ne0$. Thus there is no invisible freedom and Lemma~\ref{lem:margin} still excludes every reversible realization.

\subsection{Five distinct positive lags suffice at every rank}

Suppose two curves agree at these five lags and at zero. Combine equal support points in the difference of their measures in \eqref{eq:spec} and retain the $m$ nonzero difference weights $D_i$. If the curves differ, then
\[
                  7\le m\le8,\qquad \sum_i\rk D_i\le8 .
\]
Indeed every six or fewer columns of the six-row evaluation matrix are independent. The rank sum bound follows by subadditivity.

For $m=7$ the kernel is one-dimensional, so the $D_i$ are proportional and therefore of rank one by the budget. For $m=8$ all $D_i$ have rank one. If $a,b\in\RR^8$ form a kernel basis, we have $D_i=a_i X+b_i Y$ for two symmetric matrices $X,Y$. The eight projective points $[a_i:b_i]$ are defined and pairwise distinct, since otherwise a nonzero kernel vector could vanish on two coordinates. Thus the binary quadratic $\det(\alpha X+\beta Y)$ vanishes identically. Two nonproportional real symmetric matrices of rank one in dimension two have nonsingular sum, so all $D_i$ again belong to the same rank-one line.

At least four weights have the same sign. At each of these sites the corresponding positive measure on one side has range containing the common line, since its weight dominates the absolute difference in the positive semidefinite order. These four sites use that side's entire rank budget. Its weights could then sum only to a rank-one matrix, contradicting $\sum W_\xi=I_2$.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:counts}]
The first two subsections and Corollary~\ref{cor:26} treat full coupling. The preceding two arguments establish the sharp count with unrestricted rank for prescribed lags. Five readings suffice in particular for a prefix. For any fixed $h>0$, use \eqref{eq:log} with $v=h$ to obtain a full-coupling failure for its first four readings. This proves the prefix assertion.
\end{proof}

These counts distinguish a fixed prefix, a general prescribed choice, and a choice based on earlier readings. The four-lag construction at rank one has its lags fixed before the generators are chosen. We make no assertion here about the minimum adaptive count when rank one is allowed.

\begin{center}\small
\begin{tabular}{@{}lcc@{}}
 \toprule
 Observation scheme & Full coupling & Unrestricted rank\\
 \midrule
 Prescribed positive lags, optimal design & $3$ & $5$\\
 Prefix $h,2h,\ldots$ with arbitrary fixed $h$ & $5$ & $5$\\
 Deterministic adaptive lags & $3$ & Undetermined here\\
 Derivative prefix at zero & $3$ & $5$\\
 Distinct positive Laplace arguments & $3$ & $5$\\
 \bottomrule
\end{tabular}
\end{center}
\noindent The entries give worst-case counts of exact matrices, with $C(0)$ known. The lag rows assume \eqref{eq:promise}. Appendix~\ref{sec:other} proves the last two rows and also tests that assumption.

\clearpage
\appendix
\section{Finite integer certificates for the determinant proof}\label{sec:cert}

This appendix specifies the finite calculations used in Sections~\ref{sec:projection}, \ref{sec:nine} and~\ref{sec:eight}. All coefficient tests are exact. The filenames below identify the programs and data used for these tests. These files are not included with the paper or its supplement. A bivariate polynomial is stored as a map from pairs of nonnegative integers to integer coefficients. Multiplication adds exponent pairs and accumulates coefficients. Zero entries are discarded. For a homogeneous polynomial in three variables we set the first variable to one and record its total degree separately. This loses no coefficients.

\subsection{The Wronskian signs}\label{app:wr}

For \eqref{eq:wr} use the linear forms in $(a,d,e)$ with coefficient rows
\[
                 (0,0,0),\quad (1,0,1),\quad(2,1,2),\quad(3,2,4).
\]
The following finite instructions compute every polynomial sign needed in \eqref{eq:wrrec}.
\begin{enumerate}
\item Generate the ten pairs $0\le i\le j\le3$ lexicographically. For every six-element subset $S$, take the signed determinant of the six columns in the order generated. Skip zero determinants. Form $h$ by subtracting both indices of each pair from the corresponding counts initially equal to four, one unit per occurrence.
\item Start the product with $\det M_S$. For each of the fifteen ordered column pairs $i<j$ in $S$ multiply by $\lambda_j-\lambda_i$. Accumulate the polynomial in the row for $h$. This gives $141$ nonzero minors and $35$ nonzero accumulated rows of degree $15$.
\item For each sign $\sigma$, sort the rows in increasing order of the integer $\sigma h\cdot(0,110,238,376)$. All keys are distinct. Begin with a fresh copy of the $35$ rows. At step $j=0,\ldots,34$ sum the remaining rows coefficient by coefficient to obtain $B_j$. Discard row $h_j$, then multiply every other row $h$ by $\sigma(h-h_j)\cdot\tau$.
\end{enumerate}
With $a=1$, the degrees in $d,e$ sum to at most $15+j$ at step $j$. The first twelve sums vanish for each sign. For every subsequent sum all nonzero coefficients are negative and at least one occurs. The counts over steps $12$ through $34$ are
\[
 \begin{array}{c|rr}
     \sigma&-1&+1\\\hline
     \text{negative coefficients}&18144&18143\\
     \text{positive coefficients}&0&0
 \end{array}
\]
and $B_{12}$ agrees with $12!$ times the right side of \eqref{eq:wrcentral} for both signs. \ft{projection.py} computes the counts at each step. The second calculation, in \ft{projection\_planes.py}, uses multilinearity to check the central identity.

\subsection{The contact identity}\label{app:contact}

For \eqref{eq:lagrange} let $I=\{k,\ldots,9-l\}$. For any permutation $\pi$ of the four matrix rows let $J_\pi$ be the multiset of four coefficient indices selected from \eqref{eq:layout}. Skip a term if any index is outside $I$. For each remaining term factor
\[
                 T_\pi=\prod_{i\in J_\pi}
                            \prod_{j\in I,\ j\ne i}|m_i-m_j|.
\]
Write a difference with the larger exponent first. In variables $(p,d,e)$ divide its integer coefficients by their positive greatest common divisor to obtain its primitive linear factor. Keep the content and multiplicity of every factor. Define $L_{kl}$ as the least common multiple of the integer contents of the $T_\pi$ times the product of each primitive factor to its highest multiplicity across the $T_\pi$. This convention precedes any cancellation with the diagonal factors of two. Thus $L_{kl}>0$ and
\begin{equation}\label{eq:clear}
 N_{kl}=\sum_\pi\sgn(\pi)\,
       2^{\#\{j:\pi(j)=j\}}(-1)^{\sum_{i\in J_\pi}i}
                         \frac{L_{kl}}{T_\pi}.
\end{equation}
The alternating choice $(-1)^i$ differs from \eqref{eq:lagrange} by at most a common sign.

For $k=l=0$ the integer content is $4096$ and the total factor count is $72$. Cancel factors before multiplying. Set $p=1$ and compute \eqref{eq:clear}. Independently, for the doubled lags use
\[
        2u=-d-e,\qquad 2v=2p+d+e,\qquad 2w=4p+3d+e
\]
in \eqref{eq:quartic}, followed by \eqref{eq:discformula}. Subtract the two sides of \eqref{eq:contact} as coefficient maps. Each side has $597$ nonzero entries, with maximum individual degrees $34,30$ in $d,e$. The difference has no nonzero entry. Both original forms have degree $36$. These operations, implemented in \ft{exact.py}, prove the identity.

\subsection{A certificate on the continuous region}\label{app:cover}

Normalize $q=1$ and let $x=\sqrt{r-p}$ and $y=e/(r-p)$. In the gap region \eqref{eq:gaps} both coordinates lie in $(0,1)$ and
\[
 p=1-x^2+x^2y,\qquad d=x^2(1-y),\qquad e=x^2y .
\]
Set
\begin{equation}\label{eq:removed}
 A_{kl}=N_{kl}/x^{a_{kl}},\qquad
 (a_{kl})_{k,l=0}^2=\M{12&10&10\\10&8&8\\10&8&8}.
\end{equation}
These are polynomials by \eqref{eq:clear}. In particular $A_{00}\ge0$ on the required region by \eqref{eq:contact}. Put $(z_1,z_2,z_3,z_4)=(2p+1,p+1,p,-x^2)$. The first two $z_i^2-1$ are positive and the other two are negative. Thus $\Pi>1$ is equivalent to
\[
           R_*=\left(\prod_{i=1}^4(z_i^2-1)-\prod_{i=1}^4 z_i^2\right)/x^2>0 .
\]

\lead{Test on a rectangle}
Pull back the polynomial affinely to the unit square. For a polynomial $\sum a_{ij}X^iY^j$ of bidegree $(n,m)$ use
\begin{equation}\label{eq:bernstein}
 B_{st}=\sum_{i\le s,\ j\le t} a_{ij}
       \frac{\binom{s}{i}\binom{t}{j}}{\binom{n}{i}\binom{m}{j}},
 \qquad 0\le s\le n,\quad0\le t\le m.
\end{equation}
A test passes if all $B_{st}\ge0$ and all four corner values are strictly positive, permitting zero only at the global origin. Indeed the polynomial equals the sum of these coefficients times
$\binom ns X^s(1-X)^{n-s}\binom mt Y^t(1-Y)^{m-t}$
by the binomial formula. The basis functions are nonnegative. At each point other than the exempt corner at least one positive corner term contributes, including on subdivision edges. Integer computation uses the common scale $n!m!$ and powers of two for dyadic rescaling.

\lead{Exclusion}
Test $\widetilde P(jx)/x^4$ in the order $j=14,10,8,6,4,12$, then $-A_{00}$. The quotients are polynomials from the substitution above. If one passes, no point of the open square in this rectangle can satisfy \eqref{eq:region}.

\lead{Certification}
Test $R_*$ and all eight $A_{kl}$ with $k+l>0$. For an $A_{kl}$ that does not pass directly one may test its increment $A_{kl}(x,y)-A_{kl}(0,y)$ after dividing out the largest common powers of $x$ and $y$. Indeed, putting $b=y(1-y)$, the constant faces are the following nonnegative forms from \eqref{eq:clear}.
\begin{center}
\small
\begin{tabular}{clcl}
 \toprule
 $kl$ & $A_{kl}(0,y)$ & $kl$ & $A_{kl}(0,y)$\\
 \midrule
 $01$ & $17915904000\,y(1-8b)^2$ & $10$ & $17915904000(1-y)(1-8b)^2$\\
 $02$ & $3456\,y(3-32b)^2$ & $20$ & $3456(1-y)(3-32b)^2$\\
 $11$ & $1327104(1-9b)^2$ & $22$ & $4(1-16b)^2$\\
 $12$ & $72(1-12b)^2$ & $21$ & $72(1-12b)^2$\\
 \bottomrule
\end{tabular}
\end{center}
For $T=A_{01},A_{02}$ a third option is to test
\[
          10([x^0y^1]A_{00})T-9([x^0y^1]T)A_{00}.
\]
Both extracted coefficients are positive. Positivity of the expression and $A_{00}\ge0$ give $T>0$.

\lead{The finite subdivision}
Start at the unit square. Apply exclusion first, then certification with the options above in the given order. Retain each successful individual certificate when descending. Bisect an unresolved rectangle, alternating the $x$ and $y$ axes starting with $x$. The following leaf counts result by \eqref{eq:bernstein} in at most $18$ levels.
\[
 \begin{array}{c|rrrrrrrr}
 \text{test}& j=14&10&8&6&4&12&-A_{00}&\text{certified}\\\hline
 \text{leaves}&8&22&1&5&26&6&48&215
 \end{array}
\]
Both halves and every shared edge are covered. This proves \eqref{eq:truncated}. The calculation records the $331$ binary paths in \ft{boxes.tsv}. The program \ft{region.py} uses midpoint subdivision and \ft{contact\_check.py} tests the rectangles directly. A second cover in $(r-p)/q$ proves the same signs in $271$ leaves.

\subsection{The initial estimates and plane discriminants}\label{app:seed}

For \eqref{eq:seed}, the integer frequencies are
\[
             (0,1000,2000,2001,3001,3003,4002,4003,5004,6006).
\]
Write $d_i=\prod_{j\in I,\ j\ne i}(m_i-m_j)$. For the full set $I$, $\omega_i=|d_4/d_i|$. Comparing integer products gives
\[
\begin{gathered}
 1\le\omega_5<1.001,\quad
 \omega_3\omega_7>0.562\omega_5,\quad \omega_2\omega_6<0.563,\\
 \max(2\omega_0,\omega_1,\omega_8,2\omega_9)<0.00011,\qquad
 \max_{i\le j}(1+\one_{\{i=j\}})\omega_{\iota(i,j)}<1.51 ,
\end{gathered}
\]
where $\iota(i,j)$ is the coefficient index in matrix position $(i,j)$ of \eqref{eq:layout}.

For each $0\le k,l\le2$ take $L$ to be the least common multiple of the $|d_i|$ on $I$. At every retained index $i$ substitute
\[
       c_i=(L/d_i)\big[a_0-m_i+(b_0-a_0)x+(b_0-m_i)(m_i-a_0)y\big]
\]
with $a_0=m_k$, $b_0=m_{9-l}$. This common scaling multiplies the determinant by $L^4$. Expand \eqref{eq:layout} by the $24$ permutations. Extract its coefficients $A,\ldots,E$ in descending powers of $y$. For all nine choices $A$ is constant and positive. Evaluation at $x=1/2$ gives $8AC-3B^2>0$ in all nine cases. Compute $D(x)=4I^3-J^2$ as in \eqref{eq:Ux}. For $j=0,\ldots,12$ take
\[
                d_j^*=\sum_{i=0}^j\binom{12-i}{j-i}[x^i]D(x).
\]
In \ft{start.py} the positive ranges are as follows. All other coefficients vanish.
\[
\begin{array}{c|ccc}
 & l=0& l=1& l=2\\\hline
 k=0&0\text{--}12&0\text{--}12&0\text{--}10\\
 k=1&0\text{--}12&0\text{--}12&0\text{--}10\\
 k=2&2\text{--}12&2\text{--}12&2\text{--}10
\end{array}
\]

\clearpage
\section{Derivatives and Laplace measurements}\label{sec:other}

We give two other sharp counts to distinguish their information from that in a positive-lag reading. In this appendix the input is known to come from a generator satisfying \eqref{eq:law}. The upper bounds also test whether \eqref{eq:promise} holds. The lower bounds already hold among curves satisfying it.

\begin{theorem}\label{thm:others}
For a prefix of derivatives $C^{(j)}(0)$ starting at $j=1$, the minimum sufficient length for the reversible-realization decision is three at $\rk S=2$ and five without the rank restriction. The same two counts hold for readings of
\[
                 \widehat C(z)=\int_0^\infty \ee^{-zt}C(t)\,\dd t
\]
at distinct positive real arguments. The upper bounds for these transform readings hold for every such choice of arguments.
\end{theorem}

\subsection{A recurrence of order two}

Use the true block notation of \eqref{eq:blocks} and recover $A,S,T,L_2,L_3$ from \eqref{eq:mom}. Necessarily $A=A\T$, $S\succeq0$ and $T=T\T$ for a symmetric representation. If $\rk S=2$ the proof of Proposition~\ref{prop:orbit} requires only these tests and the first three derivatives. Indeed the true input provides $X,Y,\Lambda$ for the similarity argument. Thus the tests suffice for \eqref{eq:promise}, and \eqref{eq:rates} decides physical realization.

At all ranks the true products satisfy
\begin{equation}\label{eq:recB}
       L_{i+2}=(\tr\Lambda)L_{i+1}-(\det\Lambda)L_i
\end{equation}
by Cayley--Hamilton. When $S=0$, a symmetric representation requires $T=0$. If this holds, all $L_i=0$ and $C(t)=\ee^{tA}$. Choose $F=0$ and hidden block $\diag(A_{11},A_{22})$. This passes \eqref{eq:rates} since $a,b,c$ in \eqref{eq:macro} are nonnegative from \eqref{eq:law}.

At rank one take $S=ff\T$. In suitable hidden coordinates the symmetric blocks must be
\[
 F=[f,0],\qquad \Lambda_*=\M{p&q\\q&r},\quad q\ge0.
\]
Require $T=pS$, $L_2=kS$ and $q^2=k-p^2\ge0$. If $q=0$, \eqref{eq:recB} implies $p^2=p\tr\Lambda-\det\Lambda$. Hence $L_i=p^iS$ for every $i$. The invisible $r$ can be any nonpositive number. If $q>0$, require $L_3=jS$ and use
\begin{equation}\label{eq:rank1}
             r=(j-p^3-2pq^2)/q^2 .
\end{equation}
Indeed $k=p\tr\Lambda-\det\Lambda$ and $j=k\tr\Lambda-p\det\Lambda$ determine both recurrence coefficients since $k-p^2>0$. The candidate matches the first four products, so it matches every product by the common recurrence.

Failure of a required test rules out a symmetric representation and thus \eqref{eq:promise} by Lemma~\ref{lem:spec}. Conversely the constructed symmetric blocks give the true curve by the moment recursion and analyticity. A positive eigenvalue with a visible component would make that curve unbounded, impossible for a finite generator. The invisible part can be chosen nonpositive, proving \eqref{eq:promise}. To decide rates, vary the hidden orthogonal coordinates and apply \eqref{eq:rates}. In the free case $q=0$ the half-angle substitution gives inequalities $a_i(z)+b_i(z)r\ge0$ of degree at most four in $z$, including $-r\ge0$. When $b_i=0$ require $a_i\ge0$. For $b_i>0>b_j$ require $a_j b_i-a_i b_j\ge0$. These conditions compare every lower bound for $r$ with every upper bound. A univariate sign test of degree at most eight suffices, with all roots and the omitted rotation checked.

\lead{Lower bounds for derivatives}
For $Q_8$ choose $F=E\bar S^{1/2}$ and let $y=4(\sqrt6-\sqrt2)$ be the off-diagonal entry of $\bar S^{1/2}$. With the original $A$, choose symmetric coupling $F$ and hidden block $\sm{-72&y\\y&-72}$. This reproduces the first two derivatives. The cross-pair rates are positive since $6>y$, and the other tests hold since $36>8\sqrt6$ and $72>42$. The full curve of $Q_8$ has a negative answer by Proposition~\ref{prop:ell}.

Without a rank restriction use $Q_\pm^0$ from \eqref{eq:frozen}--\eqref{eq:negative}. The visible moments through order four agree and the fifth difference is
\[
        M_5^--M_5^+=\eta^2 q_0^2(r_--r_+)ff\T=-11ff\T/648,
        \qquad f=E(1,1)\T.
\]
Only the walk through the final diagonal entry contributes to this difference. Lemma~\ref{lem:margin} gives opposite answers.

\subsection{Recovery from resolvent values}

Uniform stationarity gives $x\T Qx=-\tfrac12\sum_{i,j}q_{ij}(x_i-x_j)^2\le0$, so the hidden compression is dissipative too. Thus the two resolvents at $z>0$ exist. Taking the visible block of $(zI-Q)^{-1}$ by a Schur complement gives
\begin{equation}\label{eq:transform}
          P_0(z):=\widehat C(z)^{-1}-zI=-A-X(zI-\Lambda)^{-1}Y\T .
\end{equation}
At full coupling write $R_i=(z_iI-\Lambda)^{-1}$ and use the leading two by two blocks to form
\[
 H_{ij}=\frac{\bar P_0(z_j)-\bar P_0(z_i)}{z_j-z_i}=\bar X R_i R_j\bar Y\T,
 \qquad N_3=\frac{H_{12}-H_{23}}{z_3-z_1}=\bar X R_1R_2R_3\bar Y\T .
\]
Both $\bar X,\bar Y$ are invertible, hence so is $N_3$. The required quantities follow in order,
\begin{equation}\label{eq:laprec}
\begin{aligned}
 L&=z_3 I-H_{12}N_3^{-1}=\bar X\Lambda\bar X^{-1},\\
 \bar S&=\left[\prod_{i=1}^3(z_i I-L)\right]N_3,\qquad \bar T=L\bar S,\\
 A&=-P_0(z_1)-E(z_1 I-L)^{-1}\bar S E\T.
\end{aligned}
\end{equation}
Use $S=E\bar S E\T$ and $T=E\bar T E\T$ in the preceding tests.

At arbitrary rank each entry of $P_0$ has numerator and denominator degrees at most two. After cross multiplication the difference of two possibilities has numerator degree at most four, so equality at five distinct positive arguments implies identity. More explicitly, for the five values $y_i$ of an entry solve $a+b z_i+c z_i^2=y_i(d+e z_i+z_i^2)$. A monic quadratic denominator exists by \eqref{eq:transform}. Every solution gives the same function after cancellation, by comparison with the true function at the five points. The expansion
\[
          -P_0(1/\xi)=A+L_0\xi+L_1\xi^2+L_2\xi^3+L_3\xi^4+O(\xi^5)
\]
then supplies the data of the preceding subsection.

\subsection{Two transform readings at full coupling}

Fix the negative instance $Q_8$. For distinct $z_1,z_2>0$ take
\[
 F=E\bar S^{1/2},\qquad J=\M{0&1\\1&0},\qquad
 \kappa=(z_1+72)(z_2+72).
\]
Construct a symmetric competitor with
\[
 \Lambda'=-72I+4J,\qquad
 F'=F\left[\frac{(z_1I-\Lambda')(z_2I-\Lambda')}{\kappa}\right]^{1/2},
 \qquad A'=A+\frac{4FJF\T}{\kappa}.
\]
The square root is positive definite. All factors in the hidden coordinates commute. Cancelling one of them for $z=z_i$ gives
\[
             A'+F'(zI-\Lambda')^{-1}(F')\T=A+S/(z+72).
\]
Thus the two transform readings coincide. The candidate has full coupling. Its visible parameters are $a'=6+1024/\kappa$ and $b'=c'=36-1536/\kappa$. The symmetric and antisymmetric eigenvalues of $\bar F'$ belong to
\[
             [8\sqrt6\cdot68/72,8\sqrt6],\qquad
             [8\sqrt2,8\sqrt2\cdot76/72]
\]
respectively. The off-diagonal entry $y'$ satisfies $0<2y'\le8(\sqrt6-\sqrt2)<10$. Since $a'>4$ and $a'+4>2y'$, the cross-pair rates are positive. Also $b'=c'>8\sqrt6$ and $a'+b'<72$, proving positivity of the other rates.

\subsection{Four transform readings at rank one}

Fix $Q_-^0$ and use $A,f$ from \eqref{eq:frozen}. With $\xi=1/(z+5)$, its function in \eqref{eq:transform} is
\[
 -P_0(z)=A+ff\T g(\xi),\qquad
 g(\xi)=\frac{s_0\xi(1+c_0\xi)}{1+c_0\xi-d_0\xi^2},\qquad
 s_0=\frac43,\quad c_0=\frac{13}6,\quad d_0=\frac{11}{144}.
\]
For any four distinct $z_i>0$ we have $0<\xi_i<1/5$. Let $e_j$ denote their elementary symmetric functions. Define
\[
\begin{aligned}
 U&=e_3+c_0e_4,& V&=e_2+c_0 U+d_0e_4,& W&=e_1+c_0V+d_0U,\\
 \kappa&=\frac{s_0(c_0-2)d_0}{1+d_0V+c_0W},&
 e&=-d_0+\kappa W/s_0,& \beta&=\kappa e_4 .
\end{aligned}
\]
Take $N(\xi)=s_0\xi(1+2\xi)+\kappa(e_4-U\xi+V\xi^2)$. Expansion gives
\begin{equation}\label{eq:fourlap}
 \begin{aligned}
 &N(\xi)(1+c_0\xi-d_0\xi^2)-s_0\xi(1+c_0\xi)(1+2\xi+e\xi^2)\\
 &\hspace{35mm}=\kappa\prod_{i=1}^4(\xi-\xi_i).
 \end{aligned}
\end{equation}
Indeed the coefficients after division by $\kappa$ in ascending order are
$e_4,c_0e_4-U,V-c_0U-d_0e_4,c_0V+d_0U-W,s_0(c_0-2)d_0/\kappa-d_0V-c_0W$.

We realize $\widetilde g=N/(1+2\xi+e\xi^2)$ by physical rates. Set
\[
 s'=s_0-\kappa(U+2e_4),\qquad
 p'=\frac{\kappa[V+2U+(4-e)e_4]}{s'},\qquad
 (q')^2=-e-p'(2+p').
\]
The bounds $e_j\le\binom4j5^{-j}$ yield $U<0.036$, $V<0.32$, $\kappa<0.017$. From $0<\kappa W/s_0<d_0/13$ we get $-d_0<e<-12d_0/13$. Substituting the bounds gives
\[
         0<\beta<0.00003,\qquad 1.33<s'<4/3,\qquad
         0<p'<0.006,\qquad 0<(q')^2<0.08,
\]
where the last lower bound uses $12d_0/13>0.006(2.006)$. Take $q'>0$ and the symmetric blocks
\[
 A'=A+\beta ff\T,\qquad
 \bar F'=\sqrt{s'/2}\M{1&1\\1&1},\qquad
 \Lambda'=\M{-6-q'&1+p'\\1+p'&-6+q'}.
\]
In the symmetric and antisymmetric hidden directions the diagonal entries are $-5+p'$ and $-7-p'$, with off-diagonal modulus $q'$. Thus the scalar function multiplying $ff\T$ after subtracting $A$ in the negative of \eqref{eq:transform} is
\[
       \beta+\frac{s'\xi[1+(2+p')\xi]}{1+2\xi+e\xi^2}=\widetilde g(\xi).
\]
By \eqref{eq:fourlap} the four readings match.

Finally $a'=31/30+\beta>1+p'$ and $a'+1+p'>2\sqrt{s'/2}$. The singleton base rates $b-2\beta,c-2\beta$ both exceed $2\sqrt{s'/2}$, and $6-q'>a'+\max(b,c)$ for $b=21/10$, $c=11/5$. All ten rates in \eqref{eq:rates} are strictly positive. The fixed minus curve has no reversible realization by Lemma~\ref{lem:margin}. This proves the remaining lower bound and Theorem~\ref{thm:others}.

\phantomsection
\addcontentsline{toc}{section}{Statement on AI assistance}
\section*{Statement on AI assistance}
OpenAI's ChatGPT and Codex generated most of the text and contributed substantially to the mathematical arguments and examples, revisions, reference checks, verification programs and their execution, figures and typesetting. The author has checked and understood the overview and the statements of the main results but has not verified all the proofs. These checks do not constitute formal proof verification or external peer review.

\phantomsection

\end{document}


\opening{MATHEMATICAL SUPPLEMENT}
{Reversible realizations of five-state\\Markov chains from three observation lags}

\section{Exact calculations for three prescribed lags}

Theorem 1.2 of the accompanying paper classifies designs of three prescribed lags. The hidden space has dimension two. The chain has five states, uniform stationary distribution and a fixed partition of sizes $2,2,1$. Its whole observed curve $C(t)=B\T\exp(tQ)B$ is symmetric and matrix completely monotone, and
\[
                    \rk\big(C''(0)-C'(0)^2\big)=2 .
\]
A design is decisive if any two curves with the same three readings agree on the existence of a reversible realization on those five states. The classifier receives only the lags. Its output concerns the design. Determining the answer for an individual curve also requires its observation matrices.

\subsection{Scope of the computational checks}

This supplement reports the methods and results. The programs, data files and transcripts named below are not included. With Python assertions enabled, the standard run of \ft{verify\_all.py} used only the standard library. The \ft{-{}-all} option added symbolic calculations and alternative implementations.

The recorded environment used Python 3.12.16, SymPy 1.14.0 and NumPy 2.3.5. Both runs checked file digests against \ft{MANIFEST.sha256} and compared each selected transcript with a fresh calculation. Changes in symbolic software can affect the printed expressions and hence the transcript comparison.

\begin{center}\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.285\linewidth}>{\raggedright\arraybackslash}p{.65\linewidth}@{}}
\toprule
Reference in the paper & Scope of the reported checks\\
\midrule
Sections 2 and 11,\newline Appendix B & State-basis inequalities, forced currents, low-rank recurrences, Jacobi moments and transform interpolation\\[3pt]
Section 3 & Two decisive integer designs and $2{,}598$ failures ($2{,}442$ rational root brackets and $156$ equal-sum cases)\\[3pt]
Sections 6, 8 and 9,\newline Appendix A & Projection signs, nine contact numerators, the continuous region and nine initial projective planes\\[3pt]
Section 10 & Analytic matching system, Schur complement, special branches and physical rate signs\\
\bottomrule
\end{tabular}
\end{center}
\newpage

\section{Input conventions and the integer grid}

The classifier accepts three distinct positive integers, rational strings such as \ft{7/26}, or plain finite decimals. Floating-point arguments to the Python interface are rejected. For the triples $(7,16,26)$, $(1,2,5)$ and $(1,2,3)$, \ft{schedule.py} returns \ft{interior}, \ft{negative-half-test} and \ft{collision}, respectively. The last label refers specifically to $t_3=t_1+t_2$ for the sorted lags. With $Z>0$, the first failure test checks $D<0$ and $315RZ\le4D^2$. The next checks $\Disc P<0$. Of the remaining cases a zero discriminant gives \ft{boundary} and a positive one gives \ft{interior}. Both are decisive.

\subsection{Long rational inputs}

The decision is printed before the diagnostics. The option \ft{-{}-decision-only} emits one line. Input decimal digits are accumulated in blocks of at most $400$. A diagnostic integer with more than $1600$ bits is printed by sign and bit length, or exactly in hexadecimal with \ft{-{}-exact-hex}. Neither parsing nor printing changes the interpreter's global conversion limit. In \ft{cli\_test.py} the two exact triples
\[
                 (7,16,26+10^{-m}),\qquad m\in\{180,5001\},
\]
are passed as plain decimals to a subprocess whose decimal-conversion limit is $640$ digits. It checks the full output, the one-line output and the hexadecimal option. This is a test of integer handling.

\subsection{Two coordinate conventions for the same lags}

The file \ft{grid.csv} uses primitive integer ratios, then doubles them to avoid halves in $u,v,w$. The file \ft{witnesses.csv} uses the original units. For an integer triple with greatest common divisor $g$, the conversion factor is $c=2/g$. The new polynomial is $c^8 P(Y/c^2)$, so the discriminant scales by $c^{24}$. The file \ft{sturm\_grid.py} checks every row by a separate square-free Sturm calculation in unshortened doubled units.

\begin{center}\small
\begin{tabular}{@{}lrl@{}}
 \toprule
 Certificate & Count & Meaning in the proof\\
 \midrule
 \ft{interior} & $2$ & No positive root and $P(0)<0$\\
 \ft{simple-root} & $2442$ & A pair $0<a<b$ with $P(a)>0>P(b)$\\
 \ft{sum-simple} & $100$ & $u=0,\ w>2v$\\
 \ft{sum-log} & $8$ & $u=0,\ w=2v$\\
 \ft{sum-first-order} & $48$ & $u=0,\ v<w<2v$\\
 \bottomrule
\end{tabular}
\end{center}
For example, in the original units of $(1,2,5)$ the bracket is $[16,32]$ with $P(16)=806225$ and $P(32)=-3559087$. The decreasing branch contains a simple root. A repeated real-root control uses $R=1$, $D=0$, $Z=4/5145$ from Example 3.3.

\lead{Counting distinct roots}
For $Z>0$ the derivative at zero is positive and the quartic has one positive critical point. If $P(0)<0$, zero, one and two distinct positive roots correspond respectively to a strict negative maximum, equality and a positive maximum. For $P(0)\ge0$ a positive value already follows. The Sturm count at $0^+$ uses the lowest nonzero coefficient to handle a zero constant term.
\newpage

\section{Reading the continuous-domain certificate}

Appendix A.3 of the paper uses $q=1$, $x=\sqrt{r-p}$ and $y=(r-q)/(r-p)$. The subdivision records where a test was proved. A retained rectangle certifies the required inequalities for every admissible point inside it. Such a rectangle can also contain inadmissible points.

\begin{center}
\begin{tikzpicture}[font=\small, text=ink, line join=round]
\begin{scope}[x=.14mm,y=.14mm]
\path[fill=teal!28,draw=ink!63,line width=.13pt]
  (0,0) rectangle (4,4)
  (0,4) rectangle (4,8)
  (4,0) rectangle (8,4)
  (4,4) rectangle (8,8)
  (0,8) rectangle (8,16)
  (8,0) rectangle (12,4)
  (8,4) rectangle (12,8)
  (12,0) rectangle (16,4)
  (12,4) rectangle (16,8)
  (8,8) rectangle (16,16)
  (0,16) rectangle (16,32)
  (16,0) rectangle (24,8)
  (16,8) rectangle (24,16)
  (24,0) rectangle (32,8)
  (24,8) rectangle (32,16)
  (16,16) rectangle (32,32)
  (0,32) rectangle (32,64)
  (32,0) rectangle (40,8)
  (32,8) rectangle (40,16)
  (40,0) rectangle (48,8)
  (40,8) rectangle (48,16)
  (32,16) rectangle (48,32)
  (48,0) rectangle (56,8)
  (48,8) rectangle (56,16)
  (56,0) rectangle (64,8)
  (56,8) rectangle (64,16)
  (48,16) rectangle (64,32)
  (32,32) rectangle (64,64)
  (0,64) rectangle (64,128)
  (64,0) rectangle (72,8)
  (64,8) rectangle (72,16)
  (72,0) rectangle (80,8)
  (72,8) rectangle (80,16)
  (64,16) rectangle (80,32)
  (80,0) rectangle (96,16)
  (80,16) rectangle (96,32)
  (64,32) rectangle (96,64)
  (96,0) rectangle (112,16)
  (96,16) rectangle (112,32)
  (112,0) rectangle (128,32)
  (96,32) rectangle (128,64)
  (64,64) rectangle (128,128)
  (0,128) rectangle (128,256)
  (128,0) rectangle (144,32)
  (144,0) rectangle (152,16)
  (152,1) rectangle (153,2)
  (153,1) rectangle (154,2)
  (152,2) rectangle (154,4)
  (154,1) rectangle (155,2)
  (155,1) rectangle (156,2)
  (154,2) rectangle (156,4)
  (152,4) rectangle (156,8)
  (156,1) rectangle (157,2)
  (157,1) rectangle (158,2)
  (156,2) rectangle (158,4)
  (158,1) rectangle (159,2)
  (159,1) rectangle (160,2)
  (158,2) rectangle (160,4)
  (156,4) rectangle (160,8)
  (152,8) rectangle (160,16)
  (144,16) rectangle (160,32)
  (128,32) rectangle (160,64)
  (160,1) rectangle (161,2)
  (161,1) rectangle (162,2)
  (160,2) rectangle (162,4)
  (162,1) rectangle (163,2)
  (163,1) rectangle (164,2)
  (162,2) rectangle (164,4)
  (160,4) rectangle (164,8)
  (164,1) rectangle (165,2)
  (165,1) rectangle (166,2)
  (164,2) rectangle (166,4)
  (166,1) rectangle (167,2)
  (167,1) rectangle (168,2)
  (166,2) rectangle (168,4)
  (164,4) rectangle (168,8)
  (160,8) rectangle (168,16)
  (168,1) rectangle (169,2)
  (169,1) rectangle (170,2)
  (168,2) rectangle (170,4)
  (170,1) rectangle (171,2)
  (171,1) rectangle (172,2)
  (170,2) rectangle (172,4)
  (168,4) rectangle (172,8)
  (172,1) rectangle (173,2)
  (173,1) rectangle (174,2)
  (172,2) rectangle (174,4)
  (174,1) rectangle (175,2)
  (175,1) rectangle (176,2)
  (174,2) rectangle (176,4)
  (172,4) rectangle (176,8)
  (168,8) rectangle (176,16)
  (160,16) rectangle (176,32)
  (176,1) rectangle (177,2)
  (177,1) rectangle (178,2)
  (176,2) rectangle (178,4)
  (178,2) rectangle (180,4)
  (176,4) rectangle (180,8)
  (180,2) rectangle (182,4)
  (182,2) rectangle (184,4)
  (180,4) rectangle (184,8)
  (176,8) rectangle (184,16)
  (184,2) rectangle (186,4)
  (186,2) rectangle (188,4)
  (184,4) rectangle (188,8)
  (188,2) rectangle (190,4)
  (190,2) rectangle (192,4)
  (188,4) rectangle (192,8)
  (184,8) rectangle (192,16)
  (176,16) rectangle (192,32)
  (160,32) rectangle (192,64)
  (128,64) rectangle (192,128)
  (192,2) rectangle (194,4)
  (194,2) rectangle (196,4)
  (192,4) rectangle (196,8)
  (196,2) rectangle (198,4)
  (198,2) rectangle (200,4)
  (196,4) rectangle (200,8)
  (192,8) rectangle (200,16)
  (200,2) rectangle (202,4)
  (202,2) rectangle (204,4)
  (200,4) rectangle (204,8)
  (204,2) rectangle (206,4)
  (206,2) rectangle (208,4)
  (204,4) rectangle (208,8)
  (200,8) rectangle (208,16)
  (192,16) rectangle (208,32)
  (208,2) rectangle (210,4)
  (210,2) rectangle (212,4)
  (208,4) rectangle (212,8)
  (212,2) rectangle (214,4)
  (214,2) rectangle (216,4)
  (212,4) rectangle (216,8)
  (208,8) rectangle (216,16)
  (216,2) rectangle (218,4)
  (218,2) rectangle (220,4)
  (216,4) rectangle (220,8)
  (220,2) rectangle (222,4)
  (222,2) rectangle (224,4)
  (220,4) rectangle (224,8)
  (216,8) rectangle (224,16)
  (208,16) rectangle (224,32)
  (192,32) rectangle (224,64)
  (224,4) rectangle (228,8)
  (228,4) rectangle (232,8)
  (224,8) rectangle (232,16)
  (232,4) rectangle (236,8)
  (236,4) rectangle (240,8)
  (232,8) rectangle (240,16)
  (224,16) rectangle (240,32)
  (240,4) rectangle (244,8)
  (244,4) rectangle (248,8)
  (240,8) rectangle (248,16)
  (248,4) rectangle (252,8)
  (252,4) rectangle (256,8)
  (248,8) rectangle (256,16)
  (240,16) rectangle (256,32)
  (224,32) rectangle (256,64)
  (192,64) rectangle (256,128)
  (128,128) rectangle (256,256)
  (0,256) rectangle (64,384)
  (64,256) rectangle (128,320)
  (64,320) rectangle (96,384)
  (96,320) rectangle (128,352)
  (96,352) rectangle (112,368)
  (96,368) rectangle (104,384)
  (104,368) rectangle (112,376)
  (112,352) rectangle (128,368)
  (0,384) rectangle (32,416)
  (0,416) rectangle (8,432)
  (8,416) rectangle (16,424)
  (16,416) rectangle (24,424)
  (32,384) rectangle (48,416)
  (48,384) rectangle (64,400)
  (48,400) rectangle (56,408)
  (64,384) rectangle (72,400)
  (72,384) rectangle (80,392)
  (128,256) rectangle (192,320)
  (128,320) rectangle (144,352)
  (144,320) rectangle (160,336)
  (144,336) rectangle (152,352)
  (160,320) rectangle (176,336)
  (192,256) rectangle (224,288)
  (192,288) rectangle (208,304)
  (224,256) rectangle (240,272)
  (256,4) rectangle (260,8)
  (260,4) rectangle (264,8)
  (256,8) rectangle (264,16)
  (264,4) rectangle (268,8)
  (264,8) rectangle (272,16)
  (256,16) rectangle (272,32)
  (272,8) rectangle (280,16)
  (280,8) rectangle (288,16)
  (272,16) rectangle (288,32)
  (256,32) rectangle (288,64)
  (288,8) rectangle (296,16)
  (296,8) rectangle (300,16)
  (300,12) rectangle (304,16)
  (288,16) rectangle (304,32)
  (304,12) rectangle (308,16)
  (304,16) rectangle (320,32)
  (288,32) rectangle (320,64)
  (256,64) rectangle (320,128)
  (320,16) rectangle (328,32)
  (328,24) rectangle (336,32)
  (320,32) rectangle (352,64)
  (320,64) rectangle (352,128)
  (256,128) rectangle (288,192)
  (288,128) rectangle (320,160)
  (288,160) rectangle (304,192)
  (304,160) rectangle (320,176)
  (256,192) rectangle (288,224)
  (256,224) rectangle (272,240)
  (288,192) rectangle (304,208)
  (320,128) rectangle (336,160);
\path[fill=rust!17,draw=ink!63,line width=.13pt]
  (198,0) rectangle (200,2)
  (200,0) rectangle (202,2)
  (202,0) rectangle (204,2)
  (204,0) rectangle (206,2)
  (206,0) rectangle (208,2)
  (208,0) rectangle (210,2)
  (210,0) rectangle (212,2)
  (212,0) rectangle (214,2)
  (214,0) rectangle (216,2)
  (216,0) rectangle (218,2)
  (218,0) rectangle (220,2)
  (220,0) rectangle (222,2)
  (222,0) rectangle (224,2)
  (224,0) rectangle (228,4)
  (228,0) rectangle (232,4)
  (232,0) rectangle (236,4)
  (236,0) rectangle (240,4)
  (240,0) rectangle (244,4)
  (244,0) rectangle (248,4)
  (248,0) rectangle (252,4)
  (252,0) rectangle (256,4)
  (104,376) rectangle (112,384)
  (112,368) rectangle (128,384)
  (8,424) rectangle (16,432)
  (0,432) rectangle (16,448)
  (16,424) rectangle (24,432)
  (24,416) rectangle (32,432)
  (16,432) rectangle (32,448)
  (48,408) rectangle (56,416)
  (56,400) rectangle (64,416)
  (32,416) rectangle (64,448)
  (0,448) rectangle (64,512)
  (72,392) rectangle (80,400)
  (64,400) rectangle (80,416)
  (80,384) rectangle (96,416)
  (64,416) rectangle (96,448)
  (96,384) rectangle (128,448)
  (64,448) rectangle (128,512)
  (152,336) rectangle (160,352)
  (160,336) rectangle (176,352)
  (176,320) rectangle (192,352)
  (160,352) rectangle (192,384)
  (192,304) rectangle (208,320)
  (240,256) rectangle (256,288)
  (224,288) rectangle (256,320)
  (192,320) rectangle (256,384)
  (128,384) rectangle (256,512)
  (256,0) rectangle (260,4)
  (260,0) rectangle (264,4)
  (264,0) rectangle (268,4)
  (288,0) rectangle (296,8)
  (296,0) rectangle (304,8)
  (304,0) rectangle (312,8)
  (320,0) rectangle (336,16)
  (328,16) rectangle (336,24)
  (336,0) rectangle (352,32)
  (304,176) rectangle (320,192)
  (256,240) rectangle (272,256)
  (272,224) rectangle (288,256)
  (288,208) rectangle (304,224)
  (304,192) rectangle (320,224)
  (288,224) rectangle (320,256)
  (336,128) rectangle (352,160)
  (320,160) rectangle (352,192)
  (352,128) rectangle (384,192)
  (320,192) rectangle (384,256)
  (384,0) rectangle (512,256)
  (256,256) rectangle (512,512);
\path[fill=blue!54,draw=ink!63,line width=.13pt]
  (152,0) rectangle (153,1)
  (153,0) rectangle (154,1)
  (154,0) rectangle (155,1)
  (155,0) rectangle (156,1)
  (156,0) rectangle (157,1)
  (157,0) rectangle (158,1)
  (158,0) rectangle (159,1)
  (159,0) rectangle (160,1)
  (160,0) rectangle (161,1)
  (161,0) rectangle (162,1)
  (162,0) rectangle (163,1)
  (163,0) rectangle (164,1)
  (164,0) rectangle (165,1)
  (165,0) rectangle (166,1)
  (166,0) rectangle (167,1)
  (167,0) rectangle (168,1)
  (168,0) rectangle (169,1)
  (169,0) rectangle (170,1)
  (170,0) rectangle (171,1)
  (171,0) rectangle (172,1)
  (172,0) rectangle (173,1)
  (173,0) rectangle (174,1)
  (174,0) rectangle (175,1)
  (175,0) rectangle (176,1)
  (176,0) rectangle (177,1)
  (177,0) rectangle (178,1)
  (178,0) rectangle (180,2)
  (180,0) rectangle (182,2)
  (182,0) rectangle (184,2)
  (184,0) rectangle (186,2)
  (186,0) rectangle (188,2)
  (188,0) rectangle (190,2)
  (190,0) rectangle (192,2)
  (192,0) rectangle (194,2)
  (194,0) rectangle (196,2)
  (196,0) rectangle (198,2)
  (128,352) rectangle (160,384)
  (208,288) rectangle (224,320)
  (224,272) rectangle (240,288)
  (268,0) rectangle (272,8)
  (272,0) rectangle (280,8)
  (280,0) rectangle (288,8)
  (300,8) rectangle (304,12)
  (304,8) rectangle (308,12)
  (308,8) rectangle (312,16)
  (312,0) rectangle (320,16)
  (352,0) rectangle (384,64)
  (352,64) rectangle (384,128);
\draw[ink,line width=.42pt] (0,0) rectangle (512,512);
\draw[rust,line width=.95pt] (144,0) rectangle (176,32);
\node[below left] at (0,0) {$0$};\node[below] at (512,0) {$1$};\node[left] at (0,512) {$1$};
\node[left] at (0,256) {$y$};\node[below] at (256,0) {$x$};\node[above,font=\small\bfseries] at (256,520) {Full subdivision};
\end{scope}
\begin{scope}[shift={(8.65,2.2)},x=1.55mm,y=1.55mm]
\path[fill=teal!28,draw=ink!63,line width=.23pt]
  (0,0) rectangle (8,16)
  (8,1) rectangle (9,2)
  (9,1) rectangle (10,2)
  (8,2) rectangle (10,4)
  (10,1) rectangle (11,2)
  (11,1) rectangle (12,2)
  (10,2) rectangle (12,4)
  (8,4) rectangle (12,8)
  (12,1) rectangle (13,2)
  (13,1) rectangle (14,2)
  (12,2) rectangle (14,4)
  (14,1) rectangle (15,2)
  (15,1) rectangle (16,2)
  (14,2) rectangle (16,4)
  (12,4) rectangle (16,8)
  (8,8) rectangle (16,16)
  (0,16) rectangle (16,32)
  (16,1) rectangle (17,2)
  (17,1) rectangle (18,2)
  (16,2) rectangle (18,4)
  (18,1) rectangle (19,2)
  (19,1) rectangle (20,2)
  (18,2) rectangle (20,4)
  (16,4) rectangle (20,8)
  (20,1) rectangle (21,2)
  (21,1) rectangle (22,2)
  (20,2) rectangle (22,4)
  (22,1) rectangle (23,2)
  (23,1) rectangle (24,2)
  (22,2) rectangle (24,4)
  (20,4) rectangle (24,8)
  (16,8) rectangle (24,16)
  (24,1) rectangle (25,2)
  (25,1) rectangle (26,2)
  (24,2) rectangle (26,4)
  (26,1) rectangle (27,2)
  (27,1) rectangle (28,2)
  (26,2) rectangle (28,4)
  (24,4) rectangle (28,8)
  (28,1) rectangle (29,2)
  (29,1) rectangle (30,2)
  (28,2) rectangle (30,4)
  (30,1) rectangle (31,2)
  (31,1) rectangle (32,2)
  (30,2) rectangle (32,4)
  (28,4) rectangle (32,8)
  (24,8) rectangle (32,16)
  (16,16) rectangle (32,32);
\path[fill=blue!54,draw=ink!63,line width=.23pt]
  (8,0) rectangle (9,1)
  (9,0) rectangle (10,1)
  (10,0) rectangle (11,1)
  (11,0) rectangle (12,1)
  (12,0) rectangle (13,1)
  (13,0) rectangle (14,1)
  (14,0) rectangle (15,1)
  (15,0) rectangle (16,1)
  (16,0) rectangle (17,1)
  (17,0) rectangle (18,1)
  (18,0) rectangle (19,1)
  (19,0) rectangle (20,1)
  (20,0) rectangle (21,1)
  (21,0) rectangle (22,1)
  (22,0) rectangle (23,1)
  (23,0) rectangle (24,1)
  (24,0) rectangle (25,1)
  (25,0) rectangle (26,1)
  (26,0) rectangle (27,1)
  (27,0) rectangle (28,1)
  (28,0) rectangle (29,1)
  (29,0) rectangle (30,1)
  (30,0) rectangle (31,1)
  (31,0) rectangle (32,1);
\draw[rust,line width=.6pt] (0,0) rectangle (32,32);\node[above,font=\small\bfseries] at (16,32.7) {Detail of lower edge};
\node[below,font=\footnotesize] at (0,0) {$9/32$};\node[below,font=\footnotesize] at (32,0) {$11/32$};\node[left,font=\footnotesize] at (0,32) {$1/16$};\node[left,font=\footnotesize] at (0,0) {$0$};
\end{scope}
\foreach \c/\y/\labeltext in {teal!28/1.25/{All nine tests pass},rust!17/.72/{Positive quartic value},blue!54/.19/{Negative $A_{00}$}}{\path[fill=\c,draw=ink!68,line width=.23pt] (8.42,\y) rectangle +(0.32,0.29);\node[anchor=west,font=\footnotesize] at (8.87,\y+.145) {\labeltext};}
\end{tikzpicture}
\end{center}

\lead{Decoding a path}
To read a path in the format of \ft{boxes.tsv}, start with $[0,1]^2$. Odd positions in the path halve the current $x$ interval and even positions halve the $y$ interval. A zero selects the lower half and a one selects the upper half. Endpoints are included. The outlined detail covers $[9/32,11/32]\times[0,1/16]$. The finest cells have side $1/512$.

\lead{Interpreting the columns}
The code \ft{N} certifies $-A_{00}>0$ and \ft{P14}, for example, certifies $\widetilde P(14x)/x^4>0$. On each of the $215$ rows labelled \ft{ok}, the third column contains one proof for each truncated determinant and one for the Rolle inequality. The plain index denotes the direct test. The suffix \ft{c} denotes the increment over $x=0$ with common monomials removed. The suffix \ft{b} denotes the linear combination with $A_{00}$ from Appendix A.3.

The files \ft{region.py} and \ft{contact\_check.py} use distinct calculations. The first builds the tree by midpoint subdivision. The second checks the paths for coverage and evaluates $215\cdot9+116=2051$ polynomial tests directly on the specified rectangles. This includes internal edges. The strict tests are needed only in the open unit square.

\lead{Two adjacent leaves}
The following paths in the enlarged detail both have horizontal interval $[152,153]/512$.
\begin{center}\small
\begin{tabular}{@{}llll@{}}
\toprule
Path & Vertical interval & Test & Proof tags\\
\midrule
\ft{001000001010000000} & $[0,1]/512$ & \ft{N} & --\\
\ft{001000001010000001} & $[1,2]/512$ & \ft{ok} & \ft{01b,02b,10,11,12,20,21,22,R}\\
\bottomrule
\end{tabular}
\end{center}
The second leaf uses two linear combinations and six direct tests for the determinants, followed by the Rolle bound. Both tests hold along the common edge. The first excludes every point of that edge from the admissible lag region.
\newpage

\section{Two reconstructions of the determinant calculations}

\subsection{Integral interpolation and the second cover}

The direct computation in \ft{exact.py} expands the numerator in equation (A.1) of the paper before substituting the normalized variables. A second computation in \ft{reconstruct.py} begins with actual integer exponents. Write $X=(r-p)/q$, $y=(r-q)/(r-p)$. Let $n$ be the homogeneous degree of the numerator. The degree array and the numbers of terms after setting $q=1$ and substituting $p=1-X+Xy$, $d=X(1-y)$, $e=Xy$ are
\[
          (n_{kl})=\M{36&28&20\\28&22&15\\20&15&14},
 \qquad (\#\text{ terms})=\M{598&352&168\\353&211&89\\165&92&72}.
\]
These term counts use $X,y$. The $597$ terms for the identity in Appendix A.2 use $p=1$ and variables $d,e$.

For $a,b=2,\ldots,n+2$, evaluate at
\[
             p=(a-1)b+1,\qquad d=b-1,\qquad e=1 .
\]
Then $q=ab$, $X=1/a$ and $y=1/b$. Multiply the contact matrix by the Vandermonde product on all retained exponents. Its entries become signed Vandermonde products on sets with one exponent deleted, with the diagonal factors of two retained. Integer elimination gives the determinant. After restoring the common denominator and cancelling the fourth power of the Vandermonde, all divisions are exact. These evaluations give $(ab)^n$ times the normalized numerator at $(1/a,1/b)$. Interpolating in $a,b$ and reversing both exponent indices recovers the normalized numerator because its degree in each variable is at most $n$.

In \ft{second\_cover.py} the rectangle variables are mapped to the positive quadrant by the inverse of $s\mapsto s/(1+s)$ on the unit interval, clearing positive denominators. Nonnegative coefficients and the corner checks certify the same inequalities. The exclusion tests in doubled units are
\[
 \widetilde P(6X)>0,\quad -A_{00}>0,\quad
 \text{or}\quad -\widetilde D>0\ \text{and}\ 
              4\widetilde D^2-315\widetilde R\widetilde Z>0 .
\]
Here the tildes denote invariants of doubled lags. They exclude $5$, $102$ and $5$ rectangles respectively. Another $159$ pass all required tests. The file \ft{second\_partition.py} obtains the same $271$ leaves by directly transforming each cell from the independently expanded polynomials.

\subsection{Projected Wronskians and initial planes}

For each of the signs in equation (6.3) the first twelve coefficient maps are zero. At steps $12,23,34$ there are respectively $395,769,1215$ nonzero coefficients for either sign. All are negative. The total counts differ only at step $33$, with $1214$ for $-1$ and $1213$ for $+1$. The second derivation in \ft{projection\_planes.py} also computes the nine initial-plane discriminants by resultants. The file \ft{finite\_tests.py} evaluates individual pencils at finite and repeated nodes as additional checks.
\newpage

\section{The Schur complement of the matching equations}

Let $A,B,C$ on this page denote the three elementary symmetric functions of $t_1,t_2,t_3$, in that order. The elimination in Section 10.3 of the paper uses the remainder modulo $t^3-At^2+Bt-C$. The column vector of coefficients of $t^j$ in the remainder basis $1,t,t^2$ is
\[
                 \M{0&0&C\\1&0&-B\\0&1&A}^{j}\M{1\\0\\0}.
\]
Apply this to the three polynomials in (10.7) after division by $t$. Stack the coefficient vectors and order the unknowns as $a,d,p,b,\ell,z,c,r,s$. Eliminating the leading seven columns gives the following Schur complement.
\begin{equation}\label{eq:suppschur}
\begin{aligned}
 -1440 W_{11}
     &=A^2B-36A^2x-4AC-2B^2+96Bx+1440x^2,\\
 -100800 W_{12}
     &=13A^3B-420A^3x-48A^2C-33AB^2\\
     &\qquad+840ABx+25200Ax^2+68BC+1680Cx,\\
 1440 W_{21}
     &=A^3-4AB+8C,\\
 302400 W_{22}
     &=39A^4-173A^2B-1260A^2x+260AC\\
     &\qquad+74B^2+3360Bx+50400x^2.
\end{aligned}
\end{equation}
Substituting $t_1=u+v$, $t_2=u+w$, $t_3=v+w$ gives $W_{21}=-uvw/180$. Inserting $x=(R+Y)/60$ in the determinant gives
\[
        544320000\det W=-7Y^4-6DY^2+840ZY+D^2-180RZ .
\]
The program \ft{generators.py} derives the matching equations by integrating the convolution. The program \ft{physical\_check.py} derives them by an augmented matrix recurrence.

\subsection{An exact base point for the lags at one, two and five units}

With $(A,B,C)=(8,17,10)$,
\[
      \det W=-\frac{(12x-1)(216000x^3-183600x^2+32580x-1997)}{15552000}.
\]
For this example the simple root $x=1/12$ also works, although it corresponds to a negative $Y$. What the coupling calculation needs is $x\ne0$. At this root,
\[
 W=\M{-1/10&-3/25\\1/30&1/25},\qquad
             \frac{\dd}{\dd x}\det W=\frac1{3000}.
\]
The normalized solution in the column order above is
\[
 \left(\frac13,-\frac{13}{20},\frac{49}{20},-\frac{13}{120},
       \frac{383}{1800},-\frac{11}{100},\frac3{70},-\frac65,1\right)\T .
\]
Replacing the last unknown by $x$ at fixed $s=1$ gives Jacobian determinant $1/216000$. This is a base point for analytic continuation in $\eps$. The existence of matching physical generators for small positive $\eps$ follows from the implicit function and rate arguments in the paper.
\newpage

\section{Checks of the physical constructions}

\subsection{A finite derivative computation}

In the $v<w<2v$ branch of Section 10.4 the two scaled matrices at $\eps=0$ coincide with
\[
          N=\M{0&0&1&0\\1&0&0&x\\0&0&0&1\\0&0&0&0}.
\]
Use the perturbation matrix $\cZ$ from the paper. Form
\[
 \begin{gathered}
  \mathcal W=\M{N&\cZ\\0&N\T},\qquad
  \dot{\mathcal W}=\diag(E_-,E_+\T),\\
  E_-=E_++\cZ e_4e_4\T,\qquad
  E_+=\diag(-43/4,-259/60,-5,-43/6).
 \end{gathered}
\]
The upper right block of $\exp(t\mathcal W)$ is the convolution in (10.6) at $\eps=0$ before restricting to its visible entries. With the unknowns held fixed, set
\[
 P_0=I_8,\quad T_0=0,\qquad
 P_{j+1}=P_j\mathcal W,\qquad T_{j+1}=T_j\mathcal W+P_j\dot{\mathcal W}.
\]
Since $N^4=0$, one has $\mathcal W^8=0$. In each term of $T_{16}$ at least eight copies of $\mathcal W$ lie on one side of the insertion. Thus $T_{16}=0$ and all subsequent terms vanish. The corresponding entries of $\sum_{j=1}^{15}t^{j-1}T_j/j!$ give the derivative of the divided matching equations before cubic reduction.

Apply the elimination of Section S5, set $r=1$, $s=0$ and insert the seven values from (10.12). Write $A_0=v+w$, $B_0=vw$. After using $Y^2=-D$, the last derivative and the remaining diagonal entry are
\[
 \frac{43(B_0+2A_0^2)(9B_0-2A_0^2)}{1134000},\qquad
 \frac{(B_0+2A_0^2)(9B_0-2A_0^2)}{18900}.
\]
Their negative ratio gives $s'(0)=-43/60$. After the common positive scale is removed, the upper bound on the smaller of the opposite-sign rates has linear coefficient $(1/6+s'(0)/2)/2=-23/240$. The files \ft{families.py} and \ft{physical\_check.py} check these reductions separately.

\subsection{Rate and moment checks}

The program \ft{rates.py} uses the five-state matrices directly. It verifies the ten rate identities, the threshold examples, the simultaneous current bounds at the attaining matrix, the rank-one fifth moment and the four-point transform identity. For the two base generators it verifies the difference $-11ff\T/648$ at order five. The logarithm check in the original grouped coordinates uses the first two rows of the coupling. Its fourth-order determinant coefficient is $-\sqrt{11}/216$. The orthonormal visible coordinates of Section 10 give $\lambda g^2q_0/12$ instead. The coordinate change has determinant $-1/\sqrt5$ on the first two grouped rows, so the signs and magnitudes agree.

\lead{AI assistance}
OpenAI's ChatGPT and Codex generated most of the text and contributed to the arguments, examples, software, checks and figure. The author has checked and understood the overview and the statements of the main results but has not verified all the proofs. The calculations have not undergone external peer review or formal proof verification.